\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt,headsep=15pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[table]{xcolor}
\usepackage{etoolbox}
\definecolor{PaperNavy}{HTML}{12365D}
\definecolor{PaperBlue}{HTML}{16549B}
\definecolor{PaperTeal}{HTML}{006961}
\definecolor{PaperCopper}{HTML}{914620}
\definecolor{PaperSlate}{HTML}{425B72}
\definecolor{PaperAccent}{HTML}{14867F}
\definecolor{PaperLine}{HTML}{B9D3D6}
\definecolor{PaperTint}{HTML}{EDF6F6}
\makeatletter
\newcommand{\PaperStyleWarning}{\PackageWarning{papercolors}{AMS style patch skipped}}
\patchcmd{\maketitle}{\uppercasenonmath\shorttitle}{}{}{\PaperStyleWarning}
\patchcmd{\maketitle}{\@nx\MakeUppercase{\the\toks@}}
  {\the\toks@}{}{\PaperStyleWarning}
\makeatother
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,
  linkcolor=PaperBlue,citecolor=PaperTeal,urlcolor=PaperTeal]{hyperref}
\hypersetup{pdftitle={Low moments of long character and zeta sums with multiplicative weights},
 pdfauthor={Zikang Dong, Weijia Wang, Hao Zhang, and Shengbo Zhao},
 pdfsubject={Character sums, multiplicative weights and low moments}}
\makeatletter
\patchcmd{\@settitle}{\uppercasenonmath\@title}{}{}{\PaperStyleWarning}
\patchcmd{\@settitle}{\@title\end{center}}
  {{\color{PaperNavy}\@title}\end{center}}{}{\PaperStyleWarning}
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}
  {{\color{PaperTeal}\authors}}{}{\PaperStyleWarning}
\patchcmd{\section}{\scshape}{\scshape\color{PaperNavy}}{}{\PaperStyleWarning}
\patchcmd{\subsection}{\bfseries}{\bfseries\color{PaperTeal}}{}{\PaperStyleWarning}
\renewcommand{\@secnumfont}{\mdseries\color{PaperTeal}}
\patchcmd{\abstract}{\scshape\abstractname.}
  {\scshape\color{PaperTeal}\abstractname.}{}{\PaperStyleWarning}
\newcommand{\PaperAbstract}{%
  \hbox{%
    \rlap{\kern\dimexpr3pc-11pt\relax
      \smash{\color{PaperTint}\vrule
        width\dimexpr\textwidth-6pc+22pt\relax
        height\dimexpr\ht\abstractbox+8pt\relax
        depth\dimexpr\dp\abstractbox+8pt\relax}}%
    \rlap{\kern\dimexpr3pc-11pt\relax
      \smash{\color{PaperAccent}\vrule width2pt
        height\dimexpr\ht\abstractbox+8pt\relax
        depth\dimexpr\dp\abstractbox+8pt\relax}}%
    \box\abstractbox}}
\patchcmd{\@setabstracta}{\box\abstractbox}{\PaperAbstract}{}{\PaperStyleWarning}

\newcommand{\PaperRunningRule}{%
  \smash{\rlap{\raisebox{-6pt}{%
    \rlap{\color{PaperLine}\rule{\textwidth}{.5pt}}%
    \ifodd\c@page\kern\dimexpr\textwidth-25pt\relax\fi
    \color{PaperAccent}\rule{25pt}{1.35pt}}}}}
\pretocmd{\@oddhead}{\PaperRunningRule\color{PaperSlate}}{}{\PaperStyleWarning}
\pretocmd{\@evenhead}{\PaperRunningRule\color{PaperSlate}}{}{\PaperStyleWarning}
\patchcmd{\ps@firstpage}{\@serieslogo}
  {\smash{\rlap{\raisebox{-23pt}{%
     \color{PaperNavy}\rule{.78\textwidth}{1.25pt}%
     \color{PaperAccent}\rule{.22\textwidth}{1.25pt}}}}\@serieslogo}
  {}{\PaperStyleWarning}
\newcommand{\StatementColor}{PaperBlue}
\AtBeginEnvironment{lemma}{\def\StatementColor{PaperNavy}}
\AtBeginEnvironment{corollary}{\def\StatementColor{PaperTeal}}
\AtBeginEnvironment{proposition}{\def\StatementColor{PaperBlue}}
\AtBeginEnvironment{hypothesis}{\def\StatementColor{PaperCopper}}
\appto\th@plain{\thm@headfont{\bfseries\color{\StatementColor}%
  \llap{\smash{\rule[-1.3pt]{2.1pt}{9.5pt}}\kern5pt}}}
\expandafter\patchcmd\csname\string\proof\endcsname
  {\itshape}{\itshape\color{PaperCopper}}{}{\PaperStyleWarning}
\let\PaperQED\qedsymbol
\renewcommand{\qedsymbol}{\textcolor{PaperCopper}{\PaperQED}}
\patchcmd{\maketag@@@}{\normalfont}{\normalfont\color{PaperBlue}}{}{\PaperStyleWarning}
\renewcommand{\fnum@table}{\textcolor{PaperTeal}{\tablename~\thetable}}
\renewcommand{\@biblabel}[1]{\textcolor{PaperBlue}{[#1]}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\allowdisplaybreaks[1]
\title[Low moments of long character and zeta sums]{Low moments of long character and zeta sums\\ with multiplicative weights}
\author{Zikang Dong}
\address{School of Mathematical Sciences, Soochow University, Suzhou 215006, P. R. China}
\email{zikangdong@gmail.com}
\author{Weijia Wang}
\address{School of Mathematics, Shandong University, Jinan 250100, P. R. China}
\email{weijiawang@amss.ac.cn}
\author{Hao Zhang}
\address{School of Mathematics, Hunan University, Changsha 410082, P. R. China}
\email{zhanghaomath@hnu.edu.cn}
\author{Shengbo Zhao}
\address{School of Mathematical Sciences, Key Laboratory of Intelligent Computing and Applications
(Tongji University), Ministry of Education, Tongji University, Shanghai 200092, China}
\email{shengbozhao@hotmail.com}

\hypersetup{bookmarksdepth=2,linktoc=all}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip76\p@}{}{\PaperStyleWarning}
\patchcmd{\@settitle}{\bfseries}{\fontsize{16.5}{21}\selectfont\bfseries}{}{\PaperStyleWarning}
\patchcmd{\@setauthors}{\centering\footnotesize}{\centering\normalsize}{}{\PaperStyleWarning}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep38\p@}{}{\PaperStyleWarning}
\patchcmd{\abstract}{\normalfont\Small}
  {\normalfont\fontsize{10.8}{15.2}\selectfont}{}{\PaperStyleWarning}
\patchcmd{\@setabstracta}{\skip@20\p@}{\skip@36\p@}{}{\PaperStyleWarning}

\newcommand{\PaperContents}{%
  \clearpage
  \pdfbookmark[1]{Contents}{paper.contents}%
  \vspace*{6pt}%
  \begingroup
    \hypersetup{linkcolor=PaperNavy}%
    \renewcommand{\tocsection}[3]{%
      \makebox[2.05em][l]{\color{PaperTeal}\ifblank{##2}{}{##2.}}##3}%
    \renewcommand{\tocsubsection}[3]{%
      \makebox[2.65em][l]{\color{PaperTeal}##2}##3}%
    \def\l@section{\@tocline{1}{10pt}{0pt}{0pt}{\normalfont\fontsize{11}{15}\selectfont\bfseries}}%
    \def\l@subsection{\@tocline{2}{2pt}{2.05em}{0pt}{\normalfont\fontsize{10.5}{14.7}\selectfont}}%
    \def\@tocpagenum##1{\hss{\color{PaperTeal}##1}}%
    \patchcmd{\@tocline}{\hfil\hbox}{%
       \kern.7em{\color{PaperLine}\leaders\hbox to .58em{\hss.\hss}\hfill}%
       \hbox}{}{\PaperStyleWarning}%
    \tableofcontents
  \endgroup
  \clearpage}
\makeatother

\begin{document}
\begin{abstract}
Fix $0<k<2$ and $B>0$. For almost all primes $q$, the $k$th
absolute moment of $\sum_{n\le x}c(n)\chi(n)$ over all characters
modulo $q$ is $\ll_{k,B}x^{k/2}(\log\log\log q)^{-k/4}$. One exceptional
set works for $c=\mu,\lambda$ and all \mbox{$\sqrt q<x\le q(\log q)^B$}.
We compare twisted second moments with a random model by bounding
shifted correlations uniformly in the cutoff.
If all Dirichlet $L$-functions are zero-free in $\Re s>7/8$, a fourth
moment estimate for additive twists gives the bound
$\ll_{k,A}x^{k/2}(\log\log q)^{-k/4}$ for almost all primes $q$,
uniformly for \mbox{$\sqrt q<x\le q^A$} with fixed $1<A<84/67$.

For $1$-bounded multiplicative weights of modulus one at primes,
we prove first-moment lower bounds $\gg q^{1/4}$ at half length for
every odd prime and $\gg T^{1/4}$ for sums of length $T$ twisted by
$n^{it}$ and averaged over $[0,T]$. For each fixed weight and
$\eps>0$, the half-length bound improves to
$\gg\sqrt q/(\log q)^{(1+\delta)/2+\eps}$ for almost all primes,
where $\delta$ is the multiplication table exponent. For \mbox{$4/3\le k<2$},
we vary the number of prime factors in our family of squarefree test
sets to minimize the power of $\log q$ lost in the lower bound.

Finally, fix $c\in\{\mu,\lambda\}$, $A>1$ and any $k>0$. Suppose
that for every sufficiently large integer $y$ the $k$th moment is
$O(y^{k/2})$ either at some prime $q\in[y^{1/A},2y^{1/A}]$ or at
height $T=y^{1/A}$. We deduce that $\zeta(s)\ne0$ for
\mbox{$\Re s>1/2+1/(Ak)$} and bound the sum of the squared moduli of the
boundary residues of the Mellin transform of the summatory function.
\end{abstract}
\maketitle
\PaperContents

\section{Introduction}\label{sec:intro}
Let $q$ be an odd prime. For $z=\chi$ a character modulo $q$ or
$z=z_t$ with $z_t(n)=n^{it}$, put $S_h(x;z)=\sum_{n\le x}h(n)z(n)$.
For every real $k>0$, define the absolute moments
\[
 M_k(h;x,q)=\frac{1}{q-1}\sum_{\chi\bmod q}|S_h(x;\chi)|^k,\qquad
 Z_k(h;x,T)=\frac1T\int_0^T |S_h(x;z_t)|^k\,dt.
\]
The character average includes the principal character, and the sum
may extend past $q$. We fix $0<k<2$ in the low-moment estimates.
Theorem~\ref{thm:zeros} and Section~\ref{sec:zeros} allow any fixed real $k>0$.
In each result we specify the range of lengths or the hypotheses on the twisted moments.
Bounds involving iterated logarithms are understood for sufficiently
large parameters.

We call $h$ \emph{admissible} if it is multiplicative, $h(1)=1$, and at each prime $p$,
\[
 |h(p)|=1,\qquad |h(p^j)|\le1\quad (j\ge2).
\]
These conditions include the M\"obius function $\mu$, the Liouville function
$\lambda(n)=(-1)^{\Omega(n)}$, and all completely multiplicative functions
taking values on the unit circle. Harper's theorem on Steinhaus random
multiplicative functions \cite{Harper20} gives the comparison scale
\begin{equation}\label{eq:scale}
 \frac{x^{k/2}}{(\log\log x)^{k/4}}.
\end{equation}
For admissible weights in the character family, Harper
\cite[Theorem~3]{Harper23} obtains an upper bound of this shape with
$\log\log(10q/x)$ in place of $\log\log x$ when $\sqrt q<x<q$.
When $x=q^\theta$ for fixed $1/2<\theta<1$, the two logarithmic factors are
asymptotic. At $x=(q-1)/2$, however, $\log\log(10q/x)$ tends to $\log\log 20$.
The behavior at this length depends on the weight. For instance, the moment
for $h=1$ has order $x^{k/2}$, as recalled in Section~\ref{sec:lower}.

\subsection{A common exceptional set for all long cutoffs}
Harper \cite[eq.~(1.2)]{Harper23} proposed a bound for the M\"obius weight beyond
the range accessible by exact orthogonality. Wang and Xu
\cite[Conjecture~1.1]{WX} state the first-moment conjecture for $\mu$ and
$\lambda$ in both families. Their conditional theorem
\cite[Theorems~1.2 and~3.1]{WX} gives the upper bound at scale
\eqref{eq:scale} for $\lambda$ in the character family up to $q^A$ for
every fixed $A>0$. Here we first average over the prime modulus. Write
$\Pi(Q)=\pi(2Q)-\pi(Q)$.

\begin{theorem}\label{thm:main}
Fix $B>0$. For $c\in\{\mu,\lambda\}$ we have
\begin{equation}\label{eq:primeavg}
 \frac{1}{\Pi(Q)}
 \sum_{\substack{Q<q\le 2Q\\q\ {\rm prime}}}
 \sup_{\sqrt q<x\le q(\log q)^B}\frac{M_k(c;x,q)}{x^{k/2}}
 \ll_{k,B} (\log\log\log Q)^{-k/4}.
\end{equation}
For each fixed $D>0$, outside a set of $O_{B,D}(\Pi(Q)(\log Q)^{-D})$
primes in $(Q,2Q]$, we have
\[
 M_k(c;x,q)\ll_{k,B} \frac{x^{k/2}}{(\log\log\log q)^{k/4}}
 \qquad\bigl(\sqrt q<x\le q(\log q)^B\bigr).
\]
The same exceptional set works for both weights, all these lengths
and every fixed $0<k<2$.
\end{theorem}

The supremum in \eqref{eq:primeavg} is taken after averaging over $\chi$.
The estimate covers half length, complete periods and sums extending
over a growing number of periods. The proof combines Davenport's
exponential-sum estimate \cite{Davenport} with a maximal inequality
for correlations at shifts divisible by $q$. Above the modulus we
must also account for the integers on which all the characters vanish.

Section~\ref{sec:average} gives two refinements. Under the uniform
bound for real zeros stated in \cite[Theorem~1.1]{Banks},
Corollary~\ref{cor:strong} reaches $q\exp((\log q)^\eta)$ for every
fixed $0<\eta<1/10$, with the saving in \eqref{eq:scale}.
Under the uniform zero-free half-plane \eqref{eq:Zhalf},
Corollary~\ref{cor:poweravg} gives
\[
 M_k(c;x,q)\ll_{k,A}x^{k/2}(\log\log q)^{-k/4}
\qquad (\sqrt q<x\le q^A,\quad 1<A<84/67)
\]
outside an exceptional set of relative size $O_A(Q^{-\delta_A})$,
where $\delta_A=1-67A/84$. In particular, at $A=5/4$ the exceptional
proportion is $O(Q^{-1/336})$. Lemma~\ref{lem:fourierfourth} bounds
the fourth moment of the additive sum by $O_\eps(X^{109/42+\eps})$.
The proof combines a fixed-modulus zero-density estimate of
Chen, Gupta and Li \cite[Theorem~1.2]{CGL} with a mean square over
rational approximations to the additive frequency.

Let $\C$ denote the class of admissible $g$ such that $g(p)=-1$ at all but
finitely many primes. The values on higher prime powers may vary at every prime.
For example $\lambda(n)\ind_{\{n\ {\rm is}\ j\text{-free}\}}$ belongs to $\C$
for $j\ge2$, with $j=2$ giving $\mu$. All three estimates apply to
each fixed $h(n)=g(n)n^{i\tau}$ with $g\in\C$ and $\tau\in\R$,
allowing constants to depend on $h$. Theorem~\ref{thm:main} itself applies
to every fixed admissible $h$ satisfying \eqref{eq:exp}.

\subsection{An arithmetic criterion}
For coprime positive integers $a,b$ define
\begin{align}
 D_{q,h}(a,b;x)&=
 \sum_{\substack{m,n\le x\\am\equiv bn\pmod q\\am\ne bn}}
             h(m)\overline{h(n)},\label{eq:Dq}\\
 D^t_{T,h}(a,b;x)&=
 \sum_{\substack{m,n\le x\\am\ne bn}}
 h(m)\overline{h(n)}\,\frac1T\int_0^T
 \left(\frac{am}{bn}\right)^{it}dt.\label{eq:Dt}
\end{align}
For $a,b<q$ put
\begin{equation}\label{eq:corrected}
 D^\sharp_{q,h}(a,b;x)=D_{q,h}(a,b;x)-
          \left|\sum_{u\le x/q}h(qu)\right|^2 .
\end{equation}
The difference between a twisted second moment and its integer
diagonal is $D^\sharp_{q,h}$ in the character family and $D^t_{T,h}$
in the continuous family. For $x<q$ the correction in
\eqref{eq:corrected} vanishes. We quantify the range of twists needed
in the comparison of Wang and Xu, described also in
\cite[\S5, eq.~(5.1)]{HarperICM}.

\begin{theorem}\label{thm:criterion}
Let $h$ be admissible and $H\to\infty$ with $H\le\exp(\sqrt{\log x})$.
In the character family assume $H<q$ and
$\max_{a,b\le H,\,(a,b)=1}|D^\sharp_{q,h}(a,b;x)|\le Cx/H$.
In the continuous family assume $H\le T$ and
$\max_{a,b\le H,\,(a,b)=1}|D^t_{T,h}(a,b;x)|\le Cx/H$.
Under the corresponding assumption one has, respectively,
\begin{equation}\label{eq:criterion}
 M_k(h;x,q)\ll_{k,C}\frac{x^{k/2}}{(\log\log H)^{k/4}},\qquad
 Z_k(h;x,T)\ll_{k,C}\frac{x^{k/2}}{(\log\log H)^{k/4}}.
\end{equation}
In particular $H=\exp((\log x)^\eta)$ for fixed $0<\eta\le1/2$
gives the upper bound at scale \eqref{eq:scale}, with a constant that may
also depend on $\eta$. This bound is unconditional at $x=q^\theta$ or
$x=T^\theta$ for each fixed $1/2<\theta<1$.
\end{theorem}

The criterion includes, for example, the weights $e^{i\alpha\Omega(n)}$,
$e^{i\alpha\omega(n)}$ and $\mu^2(n)e^{i\alpha\Omega(n)}$, where $\alpha\in\R$
and $\omega(n)$ counts distinct prime factors. For qualitative cancellation,
Corollary~\ref{cor:qual} requires an $o(x)$ estimate only for each fixed twist.
In the continuous family we explain in Corollary~\ref{cor:affine} how
correlations of fixed affine forms give $Z_k(g;x,T)=o(x^{k/2})$ for
$g\in\C$ throughout $\sqrt T<x\le T$. That argument uses the correlation
input specified there and gives no rate.

\subsection{Analytic hypotheses for individual upper bounds}
\begin{theorem}\label{thm:disc}
Let $g\in\C$. Assume the twisted reciprocal estimate of
Hypothesis~\ref{hyp:recip} on $\sigma=1/2+\delta$. For the same fixed
$\delta$, assume also that every nonprincipal $L(s,\chi)$ modulo $q$
is zero-free in
\begin{equation}\label{eq:rect}
 \Re s\ge 1/2+\delta/2,\qquad |\Im s|\le3q^3 .
\end{equation}
Then
\begin{equation}\label{eq:disc}
 M_k(g;x,q)\ll_{g,k}\frac{x^{k/2}}{(\log\log x)^{k/4}}
 \qquad (\sqrt q<x<q).
\end{equation}
The implied constant may depend on the fixed parameters of the hypotheses.
One may first change the Euler factors of $g$ on a fixed finite set
of primes, keeping the new prime-power coefficients uniformly bounded,
and then twist by $n^{i\tau}\psi(n)$ for fixed $\tau\in\R$ and any
character $\psi$ modulo $q$. The constant may also depend on $\tau$,
the set and the coefficient bound, and is uniform in $\psi$.
\end{theorem}

Hypothesis~\ref{hyp:recip} restricts the twisted reciprocal conjecture
of Wang and Xu \cite[Conjecture~2.3]{WX} to finite heights. Wang and
Xu assume GRH throughout their Section~2. In particular, their
derivation from the ratios conjecture uses RH for $\zeta$ when
treating principal Euler factors after their (2.5). Here we assume
the finite-height estimate directly. The separate condition
\eqref{eq:rect} suffices for the contour shift, and we treat the
principal character by an unconditional bound for $\sum_{n\le x}g(n)$.

For the continuous family write
\[
 F_\mu(w)=\frac1{\zeta(w)},\qquad F_\lambda(w)=\frac{\zeta(2w)}{\zeta(w)}.
\]
\begin{theorem}\label{thm:cont}
Fix $c\in\{\mu,\lambda\}$ and $0<\eta\le1/2$. For $\sqrt T<x\le T$
put $H=\exp((\log x)^\eta)$ and $V=T^3$. Suppose there are fixed
$0<\delta<1/2$ and $\omega>2\delta$ such that $\zeta(s)$ is zero-free
for $\Re s\ge1/2+\delta/2$, $|\Im s|\le3V$, and
\begin{equation}\label{eq:recipT}
 \frac1T\int_0^T (a/b)^{it}F_c(w-it)\overline{F_c(v-it)}\,dt
 =\sum_{am=bn}\frac{c(m)c(n)}{m^w n^{\bar v}}+O(T^{-\omega})
\end{equation}
uniformly for coprime $a,b\le H$, $\Re w=\Re v=\sigma=1/2+\delta$ and
$|\Im w|,|\Im v|\le V$. The error constant is independent of
$T,x,a,b,w,v$ in the stated ranges. Then for every fixed $g\in\C$,
\[
 Z_k(g;x,T)\ll_{g,k}\frac{x^{k/2}}{(\log\log x)^{k/4}},
\]
where the constant may depend on the fixed parameters. It suffices to
assume \eqref{eq:recipT} for either one of the two choices of $c$.
\end{theorem}

The series in \eqref{eq:recipT} converges absolutely by writing
$(m,n)=(bj,aj)$. RH gives the required zero-free rectangle.
The mean \eqref{eq:recipT}, uniform in two shifts up to $T^3$, is a separate
hypothesis. After two Perron integrations its error, divided by $x$, is
$\ll T^{-(\omega-2\delta)}\log^2 T$.
A mean-square estimate for a convolution tail allows us to use the original
range $a,b\le H$ even for the general weight $g$.

\subsection{Lower bounds}\label{sec:lowerintro}
\begin{theorem}\label{thm:lower}
For every admissible $h$ we have
\begin{equation}\label{eq:lower}
 \begin{aligned}
 M_k(h;x,q)&\gg_k \frac{x^{k/2}}{(\log(2x)+x^2/q)^{(2-k)/2}}
                   &&(\sqrt q<x<q),\\
 Z_k(h;x,T)&\gg_k \frac{x^{k/2}}{(\log(2x)+x^2/T)^{(2-k)/2}}
                   &&(\sqrt T<x\le T).
 \end{aligned}
\end{equation}
For any fixed $0<\eta<1$ we also have
\begin{equation}\label{eq:pointwise}
 \begin{aligned}
 M_k(h;x,q)&\gg_{\eta,k}x^{k/2}q^{-(2-k)/4}
      &&(1\le x\le (1-\eta)q),\\
 Z_k(h;x,T)&\gg_k x^{k/2-(2-k)/4}
      &&(1\le x\le T).
 \end{aligned}
\end{equation}
For $h=\mu$ the character bound in \eqref{eq:pointwise} holds
for all $1\le x<q$, with a constant depending only on $k$.

If $h\in\C$, then in the respective ranges of \eqref{eq:lower},
for each $\eps>0$,
\begin{equation}\label{eq:GRH}
 \begin{aligned}
 M_k(h;x,q)&\gg_{h,k,\eps} x^{k/2}q^{-\eps}
     &&\text{under GRH for nonprincipal characters modulo } q,\\
 Z_k(h;x,T)&\gg_{h,k,\eps} x^{k/2}T^{-\eps}
     &&\text{under RH for } \zeta.
 \end{aligned}
\end{equation}
More generally, fix $h\in\C$, $0\le\xi<1/2$ and $\eps>0$.
In the respective ranges of \eqref{eq:lower}, the zero-free hypotheses
below give
\begin{equation}\label{eq:finite}
 \begin{aligned}
 M_k(h;x,q)&\gg_{h,k,\xi,\eps} x^{k/2-\xi(2-k)} q^{-\eps},\\
 Z_k(h;x,T)&\gg_{h,k,\xi,\eps} x^{k/2-\xi(2-k)} T^{-\eps}.
 \end{aligned}
\end{equation}
The first line assumes that every nonprincipal $L(s,\chi)$ modulo $q$
is zero-free for $\Re s>1/2+\xi$, $|\Im s|\le3q^3$. The second assumes
that $\zeta(s)$ is zero-free for $\Re s>1/2+\xi$, $|\Im s|\le3T^3$.
\end{theorem}

In \eqref{eq:lower}, equal products contribute the term $\log(2x)$
and unequal products give $x^2/R$, with $R=q$ or $T$.
At $x=(q-1)/2$ and $x=T$, respectively, \eqref{eq:pointwise} gives
\[
 M_1(h;(q-1)/2,q)\gg q^{1/4},\qquad Z_1(h;T,T)\gg T^{1/4}.
\]
These estimates hold for every admissible weight. The proofs show
that a positive proportion of the second moment remains after
discarding the largest values of the sum.

For each fixed admissible weight $h$ we improve the half-length lower
bound for almost all primes. If $h\not\equiv1$, the estimates below
hold throughout $\sqrt q<x<q$.
Write $\gamma_k=(2-k)/2$ and put
\[
 \delta=1-\frac{1+\log\log 2}{\log 2}=0.086071\ldots,\qquad
 k_0=\frac{4\log 2}{2\log 2+\log\log 4}=1.6186247856\ldots .
\]
Here $\delta$ is the multiplication table exponent. Define
\[
 \rho(k)=
 \begin{cases}
  \gamma_k(1+\delta) & (0<k\le4/3),\\
  \gamma_k+k\delta/4 & (4/3<k\le k_0),\\
  \dfrac k2\big(1-2^{-2(2-k)/k}\big) & (k_0<k<2).
 \end{cases}
\]
Fix an admissible $h\not\equiv1$ and $D>0$.
Outside a set of $O_D(\Pi(Q)(\log Q)^{-D})$ primes in $(Q,2Q]$,
Proposition~\ref{prop:half} gives, for every $\eps>0$,
\[
 M_k(h;x,q)\gg_{h,k,\eps}
 \frac{x^{k/2}}{(\log Q)^{D\gamma_k+\rho(k)+\eps}}
 \qquad(\sqrt q<x<q).
\]
At $x=(q-1)/2$ this holds also for $h\equiv1$. Taking $k=1$,
$D=\eps$ and replacing $\eps$ in the displayed exponent by $\eps/2$
gives the half-length bound in the abstract.

The choice of test sum depends on $k$. Restricting the number of
prime factors of its squarefree indices reduces both the size of
the test set and its multiplicative energy. For $k>k_0$ the best
balance in our family occurs at an interior parameter. We control
a finite grid of tests before choosing $k$, so the exceptional set
is independent of $k$ and $x$. For $\mu$ and $\lambda$ the same
tests give lower bounds up to $q(\log q)^B$ for every fixed $B>0$.

For short sums, Harper \cite[Theorems~2 and~3]{Harper26} attains
the scale \eqref{eq:scale} for admissible weights in the character
family and for $h=1$ in the continuous family.
Under \eqref{eq:Zhalf}, one may take $\xi=3/8$ in both lines of
\eqref{eq:finite} for $h\in\C$.

\subsection{The length of the sums and zeros of zeta}
Harper \cite[p.~9]{HarperICM} observed that the full conjecture for
arbitrary powers would imply the Riemann hypothesis. To quantify this
implication, it suffices to know one moment bound at each sufficiently
large integer length. Its modulus or height can depend on the length.

\begin{theorem}\label{thm:zeros}
Fix $c\in\{\mu,\lambda\}$, $A>1$ and, in this theorem, any $k>0$.
Suppose that each sufficiently large integer $y$ satisfies at least
one of \eqref{eq:longq} and \eqref{eq:longT} below, with a uniform
implied constant.
\begin{align}
 M_k(c;y,q_y)&\ll y^{k/2}
 &&\text{for some prime }y^{1/A}\le q_y\le 2y^{1/A},\label{eq:longq}\\
 Z_k(c;y,y^{1/A})&\ll y^{k/2}.\label{eq:longT}
\end{align}
Put $\alpha=1/2+1/(Ak)$, $G_\mu(s)=1$ and $G_\lambda(s)=\zeta(2s)$.
Then
\begin{equation}\label{eq:open}
 C(X):=\sum_{n\le X}c(n)\ll X^\alpha,\qquad
 \zeta(s)\ne0\quad(\Re s>\alpha).
\end{equation}
Every zero of $\zeta$ on $\Re s=\alpha$ is simple, and
\begin{equation}\label{eq:residues}
 \sum_{\substack{\zeta(\rho)=0\\\Re\rho=\alpha}}
 \left|\frac{G_c(\rho)}{\rho\zeta'(\rho)}\right|^2
 \le \left(\limsup_{X\to\infty}\frac{|C(X)|}{X^\alpha}\right)^2 .
\end{equation}
If the moment selected at $y$ is $o(y^{k/2})$ as $y\to\infty$, then
\begin{equation}\label{eq:boundary}
 C(X)=o(X^\alpha),\qquad \zeta(s)\ne0\quad(\Re s\ge\alpha).
\end{equation}
The hypothesis for arbitrarily large fixed $A$ at one fixed $k$
implies the Riemann hypothesis.
\end{theorem}

The choice between \eqref{eq:longq} and \eqref{eq:longT} may vary with
$y$. A bound of the stated order for the average over the primes in
\eqref{eq:longq} suffices by positivity. In particular, a uniform bound
for $q<x\le q^A$ for all large primes, or for $T<x\le T^A$ for all
large $T$, gives the corresponding hypothesis. Bounds confined to
the individual endpoints $\lfloor q^A\rfloor$ need not cover every
integer length required in \eqref{eq:longq}.

For $Ak\le2$ the open half-plane in \eqref{eq:open} is contained in
$\Re s>1$. For $Ak>2$ it reaches inside the critical strip.
A target $\Re s>\beta$ with $1/2<\beta<1$ is attained whenever
\begin{equation}\label{eq:power}
 \frac12+\frac1{Ak}\le\beta
 \quad\Longleftrightarrow\quad A\ge\frac1{k(\beta-1/2)} .
\end{equation}
If the moment estimate is available at fixed $A$ for $k<2$
arbitrarily close to $2$, we get
\begin{equation}\label{eq:limit}
 \left|\sum_{n\le X}c(n)\right|\ll_{A,\eps}X^{1/2+1/(2A)+\eps}
 \quad(\eps>0),\qquad
 \zeta(s)\ne0\quad\left(\Re s>\frac12+\frac1{2A}\right).
\end{equation}
Table~\ref{tab:powers} gives sufficient powers for these conclusions.
The last column makes no assertion at the limiting boundary.
In particular, reaching $\Re s>7/8$ by this limiting argument
requires $A\ge4/3$. Corollary~\ref{cor:poweravg} assumes
\eqref{eq:Zhalf} and reaches $A<84/67<4/3$, so applying
Theorem~\ref{thm:zeros} to it gives no further zero-free region.
Section~\ref{sec:zeros} also treats lengths up to $R^A(\log R)^B$
and $\exp((\log R)^\kappa)$.

\begin{table}[htbp]
\caption{Sufficient exponents $A$ for a zero-free half-plane from
a moment bound through $R^A$, subject to $A>1$.}\label{tab:powers}
\centering
\renewcommand{\arraystretch}{1.15}
\arrayrulecolor{PaperAccent}
\begin{tabular}{lccc}
\toprule
\rowcolor{PaperNavy}
\color{white}Half-plane & \color{white}One fixed $k$ &
\color{white}$k=1$ & \color{white}$k\uparrow2$\\
\midrule
$\Re s>7/8$ & $8/(3k)$ & $8/3$ & $4/3$\\
\rowcolor{PaperTint}
$\Re s>3/4$ & $4/k$ & $4$ & $2$\\
$\Re s>2/3$ & $6/k$ & $6$ & $3$\\
\rowcolor{PaperTint}
$\Re s>51/100$ & $100/k$ & $100$ & $50$\\
\bottomrule
\end{tabular}
\end{table}

\section{Comparison with a random multiplicative function}\label{sec:comparison}

In the two families of Theorem~\ref{thm:criterion}, write
\[
 (A_k,R)=(M_k(h;x,q),q)\quad\text{or}\quad (A_k,R)=(Z_k(h;x,T),T),
\]
and let $\E_z$ denote the corresponding probability average. Write $D$
for \eqref{eq:corrected} or \eqref{eq:Dt}, and put
\[
 \Delta(H)=\max_{\substack{a,b\le H\\(a,b)=1}}|D(a,b;x)|,
 \qquad K_T(u)=\frac1T\int_0^T e^{itu}\,dt .
\]
Let $f$ be a Steinhaus random multiplicative function. Thus $f$ is
completely multiplicative, the $f(p)$ are independent and uniform on the
unit circle, and $\E_f f(u)\overline{f(v)}=\ind_{u=v}$. For $(a,b)=1$ set
\begin{equation}\label{eq:dh}
 d_h(a,b;x)=\sum_{j\le x/\max(a,b)}h(bj)\overline{h(aj)} .
\end{equation}
For the Liouville function this is $\lambda(ab)\lfloor x/\max(a,b)\rfloor$.
Testing $aj$ and $bj$ for squarefreeness gives
\begin{equation}\label{eq:dmu}
 d_\mu(a,b;x)=\mu(a)\mu(b)
    \sum_{\substack{j\le x/\max(a,b)\\(j,ab)=1}}\mu^2(j).
\end{equation}
In particular, for $x<q$ we have $M_2(\mu;x,q)=6x/\pi^2+O(\sqrt{x})$
and $M_2(\lambda;x,q)=\lfloor x\rfloor$.

\begin{lemma}\label{lem:compare}
For coprime $a,b\le H$ we have
\begin{equation}\label{eq:identity}
 \begin{aligned}
 \E_z z(a)\overline{z(b)}|S_h(x;z)|^2
      &=d_h(a,b;x)+D(a,b;x),\\
 \E_f f(a)\overline{f(b)}|S_h(x;f)|^2&=d_h(a,b;x).
 \end{aligned}
\end{equation}
Consequently, if $B(z)=\sum_{a,b\le H}c_{a,b}z(a)\overline{z(b)}$, then
\begin{equation}\label{eq:transfer}
 \left|\E_z B(z)|S_h(x;z)|^2-\E_f B(f)|S_h(x;f)|^2\right|
 \le \Delta(H)\sum_{a,b\le H}|c_{a,b}|.
\end{equation}
\end{lemma}

\begin{proof}
The character average detects $am\equiv bn\pmod q$ with $q\nmid mn$,
since $a,b<q$. A congruent pair with $q\mid mn$ must satisfy both
$q\mid m$ and $q\mid n$, and every such pair is congruent. Their
total weight in the unrestricted congruence sum is exactly
$|\sum_{u\le x/q}h(qu)|^2$. This includes the nonunit pairs on the
integer diagonal, which is why we subtract the full square in
\eqref{eq:corrected}. The time average gives $K_T(\log(am/bn))$,
and the random average detects $am=bn$. The integer diagonal consists
of the pairs $(m,n)=(bj,aj)$. In a general monomial we may first
cancel $(a,b)$, which is coprime to $q$ in the character family.
Linearity now gives \eqref{eq:transfer}.
\end{proof}

We choose the parameters of the conditioning argument in terms of $H$.
Let $u=\lfloor(\log H)^{1/600}\rfloor$ and put
\begin{equation}\label{eq:conditioning}
 \begin{gathered}
 L=\log P=u^{100},\qquad M=2L^{1.02},\qquad Y=2M+1,\\
 N=\lceil1.2\log L\rceil,\qquad \delta=L^{-1.3}.
 \end{gathered}
\end{equation}
Thus $M,L^{0.01}\in\N$, $L\sim(\log H)^{1/6}$, and
\begin{equation}\label{eq:logP}
 \log\log P=\tfrac16\log\log H+o(1).
\end{equation}
Let $g_j$, $-N\le j\le N+1$, be the nonnegative partition of unity
of \cite[Lemma~2.7]{WX}. In particular, $g_j(y)\le\delta$ if $|j|\le N$
and $|y-j|>1$, and $g_{N+1}(y)\le\delta$ if $|y|\le N$.
For $|m|\le M$ and $\mathbf j=(j_m)_{|m|\le M}$, define
\[
 \begin{aligned}
 t_m&=m/L^{1.01},\\
 U_m(z)&=\sum_{5\le p\le P}\left(
   \frac{h(p)z(p)}{p^{1/2+it_m}}+
   \frac{(h(p^2)-h(p)^2/2)z(p)^2}{p^{1+2it_m}}\right),\\
 G_{\mathbf j}(z)&=\prod_{|m|\le M}g_{j_m}(\Re U_m(z)).
 \end{aligned}
\]
The coefficient of $z(p)^2$ comes from the logarithm of the local
Euler factor, as in \cite[\S4.4]{Harper23}. The $J=(2N+2)^Y$ functions
$G_{\mathbf j}$ take values in $[0,1]$ and sum to one. Let $P^+(n)$
and $P^-(n)$ denote the largest and least prime factors of $n$, with
$P^+(1)=1$ and $P^-(1)=\infty$. Set
\begin{equation}\label{eq:smoothcut}
 Q_0=\exp((\log x)^{1/3}),\qquad
 S_{>Q_0}(x;f)=\sum_{\substack{n\le x\\P^+(n)>Q_0}}h(n)f(n).
\end{equation}

\begin{lemma}\label{lem:cells}
Suppose that $\Delta(H)\le Cx/H$ in Theorem~\ref{thm:criterion}. Put
\[
 A_{\mathbf j}=\E_z G_{\mathbf j}(z)|S_h(x;z)|^2,\qquad
 B_{\mathbf j}=\E_f G_{\mathbf j}(f)|S_{>Q_0}(x;f)|^2,\qquad
 \eps_0=(NL)^{-10Y}.
\]
Then uniformly in $\mathbf j$,
\begin{equation}\label{eq:cellerror}
 |A_{\mathbf j}-B_{\mathbf j}|\ll_C x\eps_0,\qquad
 |\E_z G_{\mathbf j}(z)-\E_f G_{\mathbf j}(f)|\ll\eps_0 .
\end{equation}
\end{lemma}

\begin{proof}
We adapt the polynomial approximation in \cite[Proposition~2.8]{WX}.
The available twists are bounded by $H$, and the prime-square
coefficients in $U_m$ can have modulus as large as $3/2$.
Take $S=10^4Y\lfloor\delta^{-2}\log(NL)\rfloor$ and replace each
$g_{j_m}$ by its Taylor polynomial at zero of degree $2S-1$.
Denote the resulting product by $V_{\mathbf j}$. By the derivative
estimate in \cite[Lemma~2.7 and (2.16)--(2.18)]{WX}, the remainder
in the factor indexed by $m$ is bounded in modulus by
\[
 R_m(z)=\frac{C_0N}{\delta}\frac{(2\pi/\delta)^{2S}}{(2S+1)!}
             |U_m(z)|^{2S}
\]
for an absolute constant $C_0$. Since $0\le g_j\le1$, telescoping gives
\[
 |G_{\mathbf j}(z)-V_{\mathbf j}(z)|\le W(z),\qquad
 W(z)=\sum_i R_i(z)\prod_{m<i}(1+R_m(z)).
\]
Each monomial in $V_{\mathbf j}$ or $W$ has the form
$z(a)\overline{z(b)}$ with $a,b\le B_0=P^{4SY}$, since each of at
most $2SY$ factors contributes at most a prime square. The bound
$\sum_{p\le P}(p^{-1/2}+p^{-1})\ll\sqrt P$ and \cite[(2.16)]{WX}
give a sum of absolute coefficients at most $\exp(O(S\log P))$
for each Taylor polynomial and each $R_m$. For either product
expansion, including the sum over $i$ in $W$, the bound is
$\exp(O(SY\log P))$. By \eqref{eq:conditioning},
\begin{equation}\label{eq:twistcost}
 SY\log P\ll L^{5.64}\log L\ll L^{5.65}
        \ll(\log H)^{5.65/6}=o(\log H).
\end{equation}
Also $\log(1/\eps_0)=10Y\log(NL)=o(\log H)$. Thus $B_0\le H$ and
the cost in \eqref{eq:transfer} of transferring either polynomial
with weight $|S_h|^2$ is at most
$CxH^{-1}\exp(O(L^{5.65}))\ll_C x\eps_0$.

To estimate $W$ on the random side, use \cite[Lemma~1]{Harper23}
with arbitrary complex coefficients. More explicitly, for any
integer $\ell\ge1$ take an auxiliary prime $q'>xP^{2\ell}$.
By orthogonality the character average modulo $q'$ in that lemma
equals the random average, since all indices of the expanded
Dirichlet polynomial are at most $xP^{2\ell}$. Hence
\[
 \E_f\left|\sum_{n\le x}c(n)f(n)\right|^2|U_m(f)|^{2\ell}
 \ll \left(\sum_{n\le x}|c(n)|^2\widetilde d(n)\right)
          \ell!\,(2.1\log L)^\ell .
\]
Here $\widetilde d(n)$ counts the $P$-smooth divisors of $n$. The
variance factor in the lemma is bounded, for large $L$, by
\[
 2\sum_{5\le p\le P}\left(\frac1p+\frac{6(3/2)^2}{p^2}\right)
 \le 2.1\log L.
\]
For $c=h$ the divisor sum is at most
$x\prod_{p\le P}(1-p^{-1})^{-1}\ll xL$.
For any set $\mathcal I$ of $j$ distinct grid indices, apply
H\"older's inequality with respect to $|S_h(x;f)|^2\,d\mathbb P$
and take $\ell=jS$. This gives
\[
 \begin{aligned}
 \E_f |S_h(x;f)|^2\prod_{m\in\mathcal I}R_m(f)
 &\ll xL\left(\frac{C_0N}{\delta}\right)^j
 \frac{(2\pi/\delta)^{2Sj}(jS)!(2.1\log L)^{jS}}{((2S+1)!)^j}\\
 &\le xL\left(\frac{C_0N}{\delta}\right)^j
           \left(\frac{160j\log L}{S\delta^2}\right)^{jS}.
 \end{aligned}
\]
Indeed, $(jS)!\le(jS)^{jS}$, $(2S)!\ge(2S/\exp(1))^{2S}$,
and $2.1\pi^2\exp(2)<160$. The last base is below $1/10$ for
$j\le Y$. Each nonempty subset occurs once in $W$, so the sum
is $\ll xL((1+C_0N10^{-S}/\delta)^Y-1)\ll x\eps_0$.
Taking $c(n)=\ind_{n=1}$ gives $\E_f W(f)\ll\eps_0$ as well.
Since $W\ge0$, transferring $W$ bounds the remainder also on the
original side.

Write $\Psi(x,Q_0)=\#\{n\le x:P^+(n)\le Q_0\}$. Cauchy--Schwarz
and orthogonality bound the cost of replacing $S_h$ by $S_{>Q_0}$
in the weighted random second moment by $2\sqrt{x\Psi(x,Q_0)}$.
By \cite[Lemma~2.6]{WX}, $\Psi(x,Q_0)\le x\exp(-c(\log x)^{2/3})$
for an absolute $c>0$. This gives an error $\ll x\eps_0$, since
$Y\log(NL)=o((\log x)^{1/2})$.

For the unweighted masses, character and random expectations of
the two polynomials agree exactly because $B_0<q$. In the time
average the mean of a monomial with $a\ne b$ has modulus at most
$2/(T|\log(a/b)|)\le2B_0/T$. Thus the cost of transferring either
polynomial without the weight is $\ll T^{-1}\exp(O(L^{5.65}))
\ll\eps_0$. This proves \eqref{eq:cellerror}.
\end{proof}

\section{Proof of the arithmetic criterion}\label{sec:criterion}

\subsection{Conditioning and smoothing}
Put $s=k/2$, $p_{\mathbf j}=\E_zG_{\mathbf j}(z)$ and
$v_{\mathbf j}=\E_fG_{\mathbf j}(f)$. We first take $2/3\le s<1$.
H\"older's inequality on each part of the partition gives
\begin{equation}\label{eq:conditioned}
 A_{2s}\le\sum_{\mathbf j}p_{\mathbf j}^{1-s}A_{\mathbf j}^s .
\end{equation}
Apply Lemma~\ref{lem:cells} first to $A_{\mathbf j}$ and then to
$p_{\mathbf j}$. Subadditivity of the powers $s$ and $1-s$ gives
\begin{equation}\label{eq:comparisonerrors}
 A_{2s}\ll_C \sum_{\mathbf j}v_{\mathbf j}^{1-s}B_{\mathbf j}^s
      +(Jx\eps_0)^s+(J\eps_0)^{1-s}x^s .
\end{equation}
Indeed, $\sum_{\mathbf j}p_{\mathbf j}=1$ and
$\sum_{\mathbf j}B_{\mathbf j}=\E_f|S_{>Q_0}(x;f)|^2\le x$.
As $J\eps_0\le L^{-1}$, both errors are $\ll_s x^s(\log L)^{-s/2}$.

For a nonnegative random variable $U=U(f)$ define
\[
 \mathcal L_s(U)=\sum_{\mathbf j}v_{\mathbf j}^{1-s}
          \big(\E_f[G_{\mathbf j}(f)U]\big)^s .
\]
This functional is subadditive, is homogeneous of degree $s$, and
satisfies $\mathcal L_s(U)\le(\E_f U)^s$ by H\"older's inequality.
Put $F(y)=\sum_{u\le y,\,P^+(u)\le P}h(u)f(u)$.
Write $n=mu$ uniquely with $P^-(m)>P$ and $P^+(u)\le P$.
Then $(m,u)=1$, and $P^+(n)>Q_0$ is equivalent to $P^+(m)>Q_0$
since $P<Q_0$. Conditional on the $f(p)$ for $p\le P$, the variables
$f(m)$ indexed by these $P$-rough integers form an orthonormal
system. Consequently
\[
 B_{\mathbf j}=\E_f\left[G_{\mathbf j}(f)
      \sum_{\substack{m\le x,\ P^-(m)>P\\P^+(m)>Q_0}}
       |h(m)|^2|F(x/m)|^2\right].
\]
We may drop $|h(m)|^2$ and enlarge the sum to $Q_0<m\le x$ with
$P^-(m)>P$.

We give the details of the smoothing in \cite[(3.5)--(3.7)]{WX}
for our choice of $P$. Let $X=\exp((\log x)^{1/100})$.
By $H\le\exp(\sqrt{\log x})$ we have $L\le(\log x)^{1/12}$,
$P^2=o(Q_0/X)$ and $L\log x=o(X)$. The upper bound sieve used
in \cite[Lemma~3.2]{WX} therefore gives
\[
 \sum_{\substack{Q_0<m\le x\\P^-(m)>P}}1\ll\frac{x}{L},\qquad
 \sum_{\substack{t/(1+1/X)<m\le t\\P^-(m)>P}}\frac Xm
     \ll\frac1L\qquad(t\ge Q_0).
\]
In the second bound the interval has length $t/(X+1)\gg Q_0/X$
and $X/m\ll X/t$.
Average the inequality
\[
 |F(x/m)|^2\le 2|F(x/t)|^2+2|F(x/m)-F(x/t)|^2
\]
over $m\le t\le m(1+1/X)$ with weight $X/m$.
The sum of the averaged squared increments has expectation at most
\[
 \sum_{\substack{Q_0<m\le x\\P^-(m)>P}}\frac Xm
  \int_m^{m(1+1/X)}\left(\frac xm-\frac xt+1\right)dt
 \ll \frac{x}{L}+\frac{x\log x}{X}\ll\frac{x}{L}
\]
by orthogonality and $|h(u)|\le1$. Its contribution after applying
$\mathcal L_s$ is thus $\ll(x/L)^s$. For the first term, interchange
the sum and integral and use the second sieve bound. The resulting
quantity before applying $\mathcal L_s$ is
\[
 \ll \frac1L\int_{Q_0}^{x}|F(x/t)|^2\,dt
 =\frac{x}{L}\int_1^{x/Q_0}|F(y)|^2\,\frac{dy}{y^2}.
\]
Extending the last integral to infinity and using Mellin Parseval
gives the Euler product
\[
 F_P(w)=\prod_{p\le P}\left(1+
             \sum_{\nu\ge1}\frac{h(p^\nu)f(p)^\nu}{p^{\nu w}}\right).
\]
Indeed, the Mellin transform of $F(y)$ is $F_P(w)/w$ for $\Re w>0$,
by absolute convergence for fixed $P$. We obtain
\begin{equation}\label{eq:parsevalbound}
 \begin{aligned}
 \sum_{\mathbf j}v_{\mathbf j}^{1-s}B_{\mathbf j}^s
       &\ll (x/L)^s\big(1+\mathcal R(P,s)\big),\\
 \mathcal R(P,s)&=\mathcal L_s\left(
       \int_{\R}\frac{|F_P(1/2+it)|^2}{1/4+t^2}\,dt\right).
 \end{aligned}
\end{equation}

\subsection{The weighted Euler product}
We verify the weighted version of \cite[(3.9)]{WX}, following
\cite[\S\S3.5--3.6 and 4.4]{Harper23}. The parameters satisfy
\[
 L^{0.01}\in\N,\qquad N\ge1.2\log L,\qquad
 \delta L^{1.2}(\log L)^{1/2}N\le1,
\]
the last inequality following from $L^{-0.1}(\log L)^{1/2}N=o(1)$.
Write $F_*(t)$ for $F_P(1/2+it)$ with $p=2,3$ omitted. The two
omitted factors are bounded in modulus by absolute constants. For
$p\ge5$ the sum of the nonconstant terms in a local factor has
modulus at most $1/(\sqrt p-1)<1$. The logarithm therefore has
a uniform remainder $O(p^{-3/2})$ after the quadratic term. Thus
\[
 \log|F_*(t_m)|=\Re U_m(f)+O(1),\qquad
 \E_f|F_*(t)|^{2.2}
   =\prod_{5\le p\le P}\left(1+\frac{1.21}{p}+O(p^{-3/2})\right)
   \ll L^{1.21}.
\]
The second identity follows by expanding the $1.1$ power of each
local factor and using $|h(p)|=1$.

We first record the discrete moment bound that is needed after
conditioning. Let $D_0=L^{1.01}$ and $I_v=[v-1/2,v+1/2]$ for
$v\in\Z$. Uniformly in $v$, for fixed $2/3\le s<1$,
\begin{equation}\label{eq:weightedgrid}
 \E_f\left(\frac1{D_0}
   \sum_{m:\,m/D_0\in I_v}|F_*(m/D_0)|^2\right)^s
     \ll_s \left(\frac L{\sqrt{\log L}}\right)^s .
\end{equation}
To see this directly, let
$F_0(t)=\prod_{p\le P}(1-h(p)f(p)p^{-1/2-it})^{-1}$.
The variables $h(p)f(p)p^{-iv}$ are independent and uniform on the
unit circle. Since $D_0$ is an integer, the discrete moment estimate
of \cite[Multiplicative Chaos Result~2]{Harper23} therefore gives
\eqref{eq:weightedgrid} with $F_0$ in place of $F_*$ and
$s'=(1+s)/2$ in place of $s$. On comparing the logarithms we have
\[
 \log|F_*(t)/F_0(t)|=\Re V(t)+O(1),\qquad
 V(t)=\sum_{5\le p\le P}
     \frac{(h(p^2)-h(p)^2)f(p)^2}{p^{1+2it}}.
\]
For every fixed $A>0$, both $\E_f\exp(A|\Re V(t)|)$ and
$\E_f\exp(A|\Re V'(t)|)$ are $O_A(1)$ uniformly in $t,P,h$.
Indeed, the independent summands are centered and bounded by
$O((\log p)/p)$ in both sums. Expanding each exponential for
either sign gives a product bounded by
$\exp(O_A(\sum_p(\log p)^2/p^2))$. The inequality
\[
 \sup_{t\in I_v}|\Re V(t)|
 \le |\Re V(v)|+\int_{I_v}|\Re V'(u)|\,du
\]
and Cauchy--Schwarz and Jensen's inequalities give the same
exponential moment bound for the supremum. H\"older's inequality
with exponents $s'/s$ and $s'/(s'-s)$ now proves
\eqref{eq:weightedgrid}.

To pass to the conditioned integral in \eqref{eq:parsevalbound},
split the real line into the $I_v$. Since $\E_f|F_*(t)|^2\ll L$
by orthogonality, the terms with $|v|>L^{0.01}$ contribute
\[
 \ll L^s\sum_{|v|>L^{0.01}}(1+|v|)^{-2s}
 \ll L^{s-1/300}.
\]
Fix $|v|\le L^{0.01}$. All grid points $t_m\in I_v$ have $|m|\le M$.
Write
\[
 \langle a_m\rangle_v=\frac1{D_0}\sum_{m:\,t_m\in I_v}a_m,\qquad
 W_m=|F_*(t_m)|^2,\qquad U=\langle W_m\rangle_v .
\]
Assign each $t\in I_v$ to a nearest grid point $t_m$ in $I_v$.
Each cell has length at most $D_0^{-1}$, since the endpoints are
grid points for even $D_0$ and lie halfway between grid points for
odd $D_0$. On such a cell, orthogonality gives
\[
 \E_f|F_*(t)-F_*(t_m)|^2
 \le D_0^{-2}\sum_{P^+(n)\le P}\frac{(\log n)^2}{n}
 \ll D_0^{-2}L^3=L^{0.98} .
\]
The last bound follows from $(\log n)^2\ll L^2n^{1/L}$ and
$\prod_{p\le P}(1-p^{-1+1/L})^{-1}\ll L$, since
$\sum_{p\le P}(p^{1/L}-1)/p\ll L^{-1}\sum_{p\le P}(\log p)/p\ll1$.
Integrate $|F_*(t)|^2\le 2W_m+2|F_*(t)-F_*(t_m)|^2$ over each cell.
Subadditivity and the bound on $\mathcal L_s$ by the $s$th power of
the mean then give
\[
 \mathcal L_s\left(\int_{I_v}|F_*(t)|^2\,dt\right)
 \le 2^s\mathcal L_s(U)+O(L^{0.98s}).
\]

Sample $f$ and then choose $\mathbf j$ with probabilities
$G_{\mathbf j}(f)$. Write $\E$ for expectation under this joint law.
Since $\mathbf j$ has masses $v_{\mathbf j}$, we have
\[
 \mathcal L_s(U)=\E\big[(\E[U\mid\mathbf j])^s\big]\ge \E_f U^s .
\]
The inequality follows from concavity. To obtain an upper bound from
\eqref{eq:weightedgrid}, we compare $U$ in both directions with a
function of $\mathbf j$ alone.

Put $y_m=\Re U_m(f)$, so that $\log W_m=2y_m+O(1)$. For a sufficiently
large absolute constant $C_1$ put
\[
 B_1=1.1\log L+C_1,\qquad
 b_m=\ind_{|j_m|\le B_1}e^{2j_m},\qquad B=\langle b_m\rangle_v .
\]
Let $\mathcal A_m$ be the event $L^{-2.2}\le W_m\le L^{2.2}$ and
$\mathcal M_m$ the event $|y_m-j_m|\le1$. On $\mathcal A_m\cap\mathcal M_m$
we have $|j_m|\le B_1$ and $W_m\ll b_m$. Conversely, $b_m\ll W_m$
throughout $\mathcal M_m$. Hence
\[
 \begin{aligned}
 U&\ll B+E_1, & E_1&=\langle W_m\ind_{(\mathcal A_m\cap\mathcal M_m)^c}\rangle_v,\\
 B&\ll U+E_2, & E_2&=\langle b_m\ind_{\mathcal M_m^c}\rangle_v .
 \end{aligned}
\]
Both errors may depend on $f$ and $\mathbf j$. For the first,
\[
 \E_f[W_m\ind_{\mathcal A_m^c}]
 \le L^{-2.2}+L^{-0.22}\E_f W_m^{1.1}\ll L^{0.99}.
\]
Given $f$, we have $\mathbb P(j_m=j\mid f)=g_j(y_m)$.
On $\mathcal A_m$ we have $|y_m|<N$, so the partition bounds give
$\mathbb P(\mathcal M_m^c\mid f)\ll N\delta$, including the index $N+1$.
For the second error, $B_1<N$ for large $L$. Thus for every $f$
each index contributing to $b_m\ind_{\mathcal M_m^c}$ has conditional
probability at most $\delta$ and $b_m\le e^{2B_1}\ll L^{2.2}$.
Since $\langle 1\rangle_v\le 2$, we obtain
\[
 \E E_1\ll L^{0.99}+N\delta L^{2.2},\qquad
 \E E_2\ll N\delta L^{2.2}\ll L^{0.9}\log L .
\]
Condition the first comparison on $\mathbf j$, using the measurability
of $B$, and apply the second comparison before averaging $B^s$.
Subadditivity and Jensen's inequality for the errors give
\[
 \begin{aligned}
 \mathcal L_s(U)
 &\ll \E B^s+(\E E_1)^s\\
 &\ll \E_f U^s+(\E E_1)^s+(\E E_2)^s
 \ll_s \left(\frac L{\sqrt{\log L}}\right)^s ,
 \end{aligned}
\]
where the last step uses \eqref{eq:weightedgrid}. Summing with weights
$(1+|v|)^{-2s}$ and including the tail $|v|>L^{0.01}$ proves, for fixed $s$,
\[
 \mathcal R(P,s)\ll_s
 \left(\frac{L}{1+(1-s)\sqrt{\log L}}\right)^s .
\]

\subsection{Conclusion and qualitative forms}
Equations \eqref{eq:comparisonerrors} and \eqref{eq:parsevalbound}
now give $A_{2s}\ll_{s,C}x^s(\log L)^{-s/2}$. For $0<s<2/3$
the same estimate follows from $A_{2s}\le A_{4/3}^{3s/2}$.
By \eqref{eq:logP} this proves \eqref{eq:criterion}. In particular,
$H=\exp((\log x)^\eta)$ gives $\log\log H=\eta\log\log x$.

For fixed $m$ the nonzero integers $am-bn$ are distinct as $n$
varies. Since $|\log(u/v)|\ge |u-v|/\max(u,v)$, summation gives
\[
 |D^t_{T,h}(a,b;x)|\ll\frac{Hx^2\log(2Hx)}T\qquad (a,b\le H).
\]
The continuous criterion thus applies unconditionally if
$T\ge H^2x\log(2Hx)$. In the character family $Hx<q$ makes the
off-diagonal empty. These conditions hold for $x=T^\theta$ and
$x=q^\theta$, respectively, when $1/2<\theta<1$ and
$0<\eta\le1/2$ are fixed. This completes the proof of
Theorem~\ref{thm:criterion}.

\begin{corollary}\label{cor:qual}
Let $h$ be admissible. Along any sequence of prime moduli
$q\to\infty$ and lengths $x\to\infty$, suppose that
$D^\sharp_{q,h}(a,b;x)=o_{a,b}(x)$ for each fixed coprime pair $a,b$.
Then $M_k(h;x,q)=o(x^{k/2})$ for every fixed $0<k<2$.
Likewise, along any sequence $T\to\infty$ with $x\to\infty$,
the conditions $D^t_{T,h}(a,b;x)=o_{a,b}(x)$ for all such pairs
imply $Z_k(h;x,T)=o(x^{k/2})$.
\end{corollary}

\begin{proof}
For each integer $j\ge3$, only finitely many pairs occur in
$\Delta(j)$. Choose a threshold $R_j$ beyond which
$\Delta(j)\le x/j$ and $j\le\exp(\sqrt{\log x})$, with $j<R$. We may take
the $R_j$ strictly increasing to infinity. Set $H=j$ when
$R_j\le R<R_{j+1}$ and apply Theorem~\ref{thm:criterion} with $C=1$.
\end{proof}

The following qualitative estimate uses correlations of fixed affine
forms. We specify the two external results used in its proof.

\begin{corollary}\label{cor:affine}
Assume the affine correlation result and the uniform
nonpretentiousness estimate of \cite[Corollary~1.3 and Lemma~18.5]{Affine}.
For every fixed $g\in\C$ and $0<k<2$ we have
\[
 Z_k(g;x,T)=o_{g,k}(x^{k/2})
 \qquad\text{uniformly for }\sqrt T<x\le T .
\]
\end{corollary}

\begin{proof}
For every fixed Dirichlet character $\chi$, the sum
\[
 \sum_{p\le X}\frac{1-\Re(g(p)\overline{\chi(p)}p^{-it})}{p}
\]
differs from the corresponding sum for $\lambda$ by at most
$2\sum_{p:\,g(p)\ne-1}1/p=O_g(1)$, uniformly in $X,t$.
By \cite[Lemma~18.5]{Affine}, its infimum over $|t|\le X$ tends
to infinity. The same holds for $\overline g$.
Thus \cite[Corollary~1.3]{Affine} gives
\begin{equation}\label{eq:affinefixed}
 \sum_{1\le j\le K}g(a_1j+b_1)\overline{g(a_2j+b_2)}=o(K)
\end{equation}
for fixed integers $a_1,a_2\ge1$, $b_1,b_2\ge0$ with
$a_1b_2\ne a_2b_1$.

Fix coprime $a,b$ and $\phi\in C_c^\infty(\R)$. For
$\widehat\phi(y)=\int_{\R}\phi(u)e^{iuy}\,du$ define
\[
 I_\phi(a,b)=\int_{\R}\phi(u)(a/b)^{iTu}
                  |S_g(x;z_{Tu})|^2\,du .
\]
Expanding the square gives the diagonal
$\widehat\phi(0)d_g(a,b;x)$. Group the other terms by
$d=am-bn\ne0$. Since $T\ge x$ and $m,n\le x$,
\[
 T|\log(am/bn)|\ge\frac{T|d|}{\max(am,bn)}
 \ge\frac{|d|}{\max(a,b)} .
\]
Each group contains at most $x$ terms. By rapid decay of
$\widehat\phi$, for any fixed $A>1$ the groups with $|d|>D\ge1$
contribute $O_{\phi,a,b,A}(xD^{1-A})$ in total, uniformly in $T\ge x$.

Fix $0<|d|\le D$ and take the first positive solution $(m_0,n_0)$
of $am-bn=d$. The other positive solutions are
$(m_0+bj,n_0+aj)$ with $j\ge1$. Since $bn_0-am_0=-d\ne0$,
\eqref{eq:affinefixed} gives
\[
 A_d(u):=\sum_{1\le j\le u}g(m_0+bj)\overline{g(n_0+aj)}
        =o_{a,b,d,g}(u).
\]
In particular $\max_{1\le u\le x}|A_d(u)|=o_{a,b,d,g}(x)$.
Indeed, for each $\eps>0$ choose $u_0$ so that $|A_d(u)|\le\eps u$
for $u\ge u_0$ and bound the earlier sums by $u_0$.

The restrictions $m,n\le x$ give an initial interval of $j$ of length
at most $x$. Along it $T\log(am/bn)$ is monotone, so the weights are
bounded by $\|\widehat\phi\|_\infty$ and have total variation at most
$\|\widehat\phi'\|_1$. Partial summation gives $o(x)$ for this fixed
$d$, uniformly in $T\ge x$, including the $O_\phi(1)$ contribution
of the first solution. Letting $x\to\infty$ with $D$ fixed and then
$D\to\infty$ gives
\[
 I_\phi(a,b)=\widehat\phi(0)d_g(a,b;x)+o_{\phi,a,b,g}(x)
\]
uniformly for $T\ge x$ as $x\to\infty$.

Finally choose real smooth compactly supported functions
$0\le\phi_-\le\ind_{[0,1]}\le\phi_+$ with
$\int_{\R}(\phi_+-\phi_-)\,du<\eps$. Define $I_{\ind_{[0,1]}}$ by
the same integral. Taking absolute values removes the phase
$(a/b)^{iTu}$, so the untwisted estimate at $(1,1)$ gives
\[
 |I_{\ind_{[0,1]}}(a,b)-I_{\phi_-}(a,b)|
 \le I_{\phi_+-\phi_-}(1,1)\le\eps x+o_{\eps,g}(x).
\]
Since $|d_g(a,b;x)|\le x$ and $|1-\widehat\phi_-(0)|\le\eps$, we get
\[
 |D^t_{T,g}(a,b;x)|
 =|I_{\ind_{[0,1]}}(a,b)-d_g(a,b;x)|
 \le 2\eps x+o_{\eps,a,b,g}(x).
\]
Letting $x\to\infty$ and then $\eps\downarrow0$ proves the required
$o_{a,b,g}(x)$ estimate. Corollary~\ref{cor:qual}
applied along every sequence in the stated range proves the result.
\end{proof}

The argument gives no rate of decay. In the character family the
corresponding shifts $am-bn$ are nonzero multiples of $q$, so
\eqref{eq:affinefixed} does not apply to them.

\section{Averaging over prime moduli}\label{sec:average}

\subsection{Exponential sums}
For a fixed admissible $h$ put $e(u)=\exp(2\pi i u)$ and
$F_X(\alpha)=\sum_{n\le X}h(n)e(n\alpha)$. We first assume that
\begin{equation}\label{eq:exp}
 \sup_{\alpha\in\R}|F_X(\alpha)|\ll_{A,h}X(\log(2X))^{-A}
       \qquad (X\ge2,\ A>0).
\end{equation}
Davenport's theorem \cite{Davenport} gives \eqref{eq:exp} for $\mu$.
For $g\in\C$ write $\beta=g*1$, where $*$ denotes Dirichlet
convolution and $1$ is the constant function. Then
\begin{equation}\label{eq:beta}
 g=\beta*\mu,\qquad
 \sum_{d\ge1}\frac{|\beta(d)|+|\beta(d)|^2}{d^\sigma}<\infty
       \qquad(\sigma>1/2).
\end{equation}
Indeed $\beta(p)=0$ outside a fixed finite set of primes, and
$|\beta(p^j)|\le j+1$. For each of the two series the local factors
away from the exceptional primes are $1+O_\sigma(p^{-2\sigma})$.

In the convolution sum over $d\le\sqrt X$ apply Davenport's estimate
at length $X/d$ and frequency $d\alpha$, using $\sum_d|\beta(d)|/d<\infty$.
The terms with $d>\sqrt X$ cost at most
$X^{7/8}\sum_d|\beta(d)|d^{-3/4}$. This proves \eqref{eq:exp} for $g$.
For $h(n)=g(n)n^{i\tau}$ with $\tau$ fixed, partial summation gives
the same estimate. In detail, the integral is bounded by
$|\tau|\int_1^X |F_{u,g}(\alpha)|\,du/u$, where $F_{u,g}$ denotes
the sum with coefficients $g$. Use the trivial bound up to $\sqrt X$
and the preceding estimate thereafter. These arguments also preserve
a factor $\exp(-c(\log X)^\gamma)$, for fixed $0<\gamma<1$, in place
of $(\log(2X))^{-A}$, with a possible decrease in $c>0$.

\subsection{A maximal estimate for the shifted correlations}
Write $\ell=\log Q$ and let $\E_q$ denote the average over primes
in $(Q,2Q]$. Take $U\ge 2Q$ and an integer $H\to\infty$ such that
\[
 H\le\exp(\sqrt{\ell}/2),\qquad HU=o(Q^2).
\]
We apply the criterion with this single $H$ for all $\sqrt q<x\le U$.
Define
\[
 \mathcal E_h(N)=\int_0^1|F_N(\alpha)|^4\,d\alpha,\qquad
 V_q=\sup_{\sqrt q<x\le U}\,
 \max_{\substack{a,b\le H\\(a,b)=1}}\frac{|D_{q,h}(a,b;x)|}{x}.
\]
The quantity $V_q$ uses the unrestricted congruence in \eqref{eq:Dq}.
We apply the correction \eqref{eq:corrected} after averaging.

For positive integers $a,b$ write
\[
 C_{a,b;X}(v)=
 \sum_{\substack{m,n\le X\\am-bn=v}} h(m)\overline{h(n)}.
\]
We first prove that for integers $N\ge2$,
\begin{equation}\label{eq:maximal-coeff}
 \sum_{v\in\Z}\sup_{1\le X\le N}|C_{a,b;X}(v)|^2
 \ll (\log(2N))^4\mathcal E_h(N)
\end{equation}
uniformly in $a,b$. For $u,w\in\R/\Z$, let $C_N(v;u,w)$ be the
$v$th Fourier coefficient of
$F_N(a\alpha+u)\overline{F_N(b\alpha+w)}$ as a function of $\alpha$.
By Parseval and Cauchy--Schwarz,
\[
 \sum_v|C_N(v;u,w)|^2
 =\int_0^1 |F_N(a\alpha+u)F_N(b\alpha+w)|^2\,d\alpha
 \le\mathcal E_h(N).
\]
Indeed both dilations preserve normalized Lebesgue measure on the
circle. With $P_X(u)=\sum_{j\le X}e(ju)$, orthogonality gives
\[
 C_{a,b;X}(v)=\int_0^1\int_0^1 C_N(v;u,w)
               \overline{P_X(u)}P_X(w)\,du\,dw .
\]
For every $X\le N$ we have $|P_X(u)|\le
K_N(u):=\min(N,\|u\|_{\R/\Z}^{-1})$, and $\int_0^1 K_N\ll\log(2N)$.
Majorizing both kernels before taking the supremum, then using
Minkowski's integral inequality in $\ell^2(\Z)$, proves
\eqref{eq:maximal-coeff}.

If $x<q/H$, the off-diagonal is empty. On $N/2<x\le N$,
\[
 D_{q,h}(a,b;x)=\sum_{0<|j|\le HN/Q}C_{a,b;x}(jq).
\]
For $N\le2U$ and $Q$ sufficiently large, $HN<Q^2$. A nonzero integer
of modulus at most $HN$ has at most one prime divisor exceeding $Q$.
Consequently all the nonzero contributions correspond to distinct
integers $jq$ as $(q,j)$ varies. By Cauchy--Schwarz in $j$ and
\eqref{eq:maximal-coeff},
\[
 \sum_{\substack{Q<q\le 2Q\\q\ {\rm prime}}}
       \sup_{N/2<x\le N}|D_{q,h}(a,b;x)|^2
 \ll \frac{HN}{Q}(\log(2N))^4\mathcal E_h(N).
\]
Divide by $(N/2)^2$, sum over at most $H^2$ twists and over dyadic
$N$, and use $\Pi(Q)\asymp Q/\ell$. We obtain
\begin{equation}\label{eq:maximal-average}
 \E_q V_q^2\ll
 \frac{H^3\ell^5}{Q^2}
 \sum_{\substack{Q/H\le N\le2U\\N=2^j}}\frac{\mathcal E_h(N)}{N}.
\end{equation}

\subsection{The exceptional primes and their contribution}
Let $\mathcal B$ consist of the primes with $V_q>1/H$ and put
$p=\#\mathcal B/\Pi(Q)$, so that $p\le H^2\E_q V_q^2$.
The square in \eqref{eq:corrected}, divided by $x$, is at most
$x/q^2\le U/Q^2=o(1/H)$. Thus on the complement of $\mathcal B$
Theorem~\ref{thm:criterion} gives
\[
 \sup_{\sqrt q<x\le U}\frac{M_k(h;x,q)}{x^{k/2}}
       \ll_k(\log\log H)^{-k/4}.
\]
To retain all primes in the average we also need an estimate on
$\mathcal B$. The identity \eqref{eq:identity} at $a=b=1$ yields
$M_2(h;x,q)\le x(1+V_q)$, since the correction is nonpositive.
Hence $M_k(h;x,q)/x^{k/2}\le (1+V_q)^{k/2}\le1+V_q^{k/2}$, and
H\"older's inequality gives
\begin{equation}\label{eq:bad-average}
 \E_q\left[\ind_{\mathcal B}(q)\sup_{\sqrt q<x\le U}
            \frac{M_k(h;x,q)}{x^{k/2}}\right]
 \le p+p^{1-k/4}(\E_q V_q^2)^{k/4}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $H=\lfloor\ell\rfloor$ and $U=2Q(\log(2Q))^B$. By Parseval
and \eqref{eq:exp}, for every $J>0$,
\[
 \mathcal E_h(N)\le N\|F_N\|_\infty^2
 \ll_{J,h} N^3\ell^{-2J}\qquad(Q/H\le N\le2U).
\]
The sum of $N^2$ over these dyadic $N$ is $O(U^2)$, so
\eqref{eq:maximal-average} gives
$\E_q V_q^2\ll_{J,h,B}\ell^{8+2B-2J}$.
Choose $2J>D+2B+12$. Then $p\ll_{h,B,D}\ell^{-D}$ and
\eqref{eq:bad-average} is negligible in \eqref{eq:primeavg}.
The bound on the remaining primes follows from
$\log\log H\sim\log\log\log Q$. For $\mu$ and $\lambda$ take the
union of their exceptional sets.
\end{proof}

At $x_q=(q-1)/2$ and $q\ge7$, an example of a correlation in the
criterion is
\begin{equation}\label{eq:moving}
 D_{q,c}(3,1;x_q)=\sum_{q/3<m\le(q-1)/2}c(m)c(3m-q)
       \qquad(c=\mu,\lambda).
\end{equation}
Indeed the only nonzero multiple of $q$ attainable by $3m-n$ is $q$.
The shift varies with $q$, which makes \eqref{eq:maximal-coeff} useful on average.
This argument gives no cancellation in \eqref{eq:moving} for a prescribed prime.

\subsection{A stronger bound from the exclusion of exceptional real zeros}
The additional input is the existence of an absolute $c_*>0$ such that
\begin{equation}\label{eq:realzeros}
 (1-\beta)\log d\ge c_*
 \quad\text{if }0<\beta<1,\quad L(\beta,\psi)=0,
\end{equation}
for every real primitive nonprincipal character $\psi$ of conductor
$d\ge3$. This is the uniform conclusion of \cite[Theorem~1.1]{Banks}.
Only this subsection of the proof of the prime-modulus estimates uses
\eqref{eq:realzeros}.

\begin{corollary}\label{cor:strong}
Assume \eqref{eq:realzeros} and fix $0<\eta<1/10$. For every $D>0$,
outside a set of $O_{\eta,D}(\Pi(Q)(\log Q)^{-D})$ primes in
$(Q,2Q]$, one has simultaneously for $c=\mu,\lambda$
\[
 M_k(c;x,q)\ll_{k,\eta}
 \frac{x^{k/2}}{(\log\log q)^{k/4}}
 \qquad \bigl(\sqrt q<x\le q\exp((\log q)^\eta)\bigr).
\]
The exceptional set is independent of $k$. The average over all these
primes, including the exceptional ones, satisfies
\[
 \E_q\sup_{\sqrt q<x\le q\exp((\log q)^\eta)}
 \frac{M_k(c;x,q)}{x^{k/2}}
 \ll_{k,\eta}(\log\log Q)^{-k/4}.
\]
Both assertions extend to each fixed $h(n)=g(n)n^{i\tau}$ with
$g\in\C$ and $\tau\in\R$, with constants allowed to depend on $h$.
\end{corollary}

\begin{proof}
For each length $X$, take $N=\lfloor X\rfloor$ and denote the
conductor cutoff of Tao and Ter\"av\"ainen
\cite[eq.~(1.1) and Definition~2.1]{TT} by
$Q_{\rm TT}=\exp((\log N)^{1/10})$. Choose their sufficiently small
absolute constant $c_0$ with $0<c_0<c_*$. For $3\le d<Q_{\rm TT}$,
\eqref{eq:realzeros} gives
$1-\beta\ge c_*/\log d>c_0/\log Q_{\rm TT}$.
The trivial character has no real zero in $(0,1)$.
Thus there is no $Q_{\rm TT}$-Siegel zero in that definition and
$\mu_{\rm Siegel}=0$.

Fix $\gamma$ strictly between $\eta$ and $1/10$.
Apply \cite[Theorem~2.7, eq.~(2.12)]{TT} with their parameter $k_{\rm TT}=2$,
$\eps=1/10-\gamma$, the interval $[1,N]$ and the circle $\R/\Z$
with its degree-one filtration. The polynomial sequence is
$n\mapsto n\alpha$ and the test function is $u\mapsto e(u)$.
The dimension, complexity and Lipschitz constant are bounded
independently of $\alpha$. It follows that
\[
 \sup_{\alpha\in\R}\left|\sum_{n\le X}\mu(n)e(n\alpha)\right|
 \ll_\gamma X\exp\big(-c_1(\log X)^\gamma\big)
\]
for some $c_1>0$. The convolution and partial summation at the start
of this section give the same shape of bound for the stated $h$.
Choose $H=\lfloor\exp(\ell^\eta)\rfloor$ and
$U=2Q\exp((\log(2Q))^\eta)$. For $Q/H\le N\le2U$, we have
$\log N\asymp\ell$ and
$\mathcal E_h(N)\le N\|F_N\|_\infty^2\ll_{h,\gamma}
N^3\exp(-c_2\ell^\gamma)$ for some $c_2>0$. Thus
\[
 H^2\E_q V_q^2\ll_{h,\gamma} H^5\ell^5(U/Q)^2\exp(-c_2\ell^\gamma)
 \ll_{h,\eta,D}\ell^{-D},
\]
by \eqref{eq:maximal-average}, on taking $\gamma=(\eta+1/10)/2$.
Both bounds now follow from $\log\log H\sim\eta\log\log Q$ and
\eqref{eq:bad-average}, taking the union for the two weights.
\end{proof}

\subsection{A power range under a common zero-free half-plane}

For the extension to powers of the modulus we assume the common
zero-free half-plane
\begin{equation*}\tag{Z}\label{eq:Zhalf}
 L(s,\chi)\ne0\qquad(\Re s>7/8)
 \quad\text{for every Dirichlet character $\chi$.}
\end{equation*}
This includes $\zeta(s)$ and allows the pole at $s=1$ for principal
characters. The bound stated in \cite[Main theorem]{Liu} implies
\eqref{eq:Zhalf}.

\begin{corollary}\label{cor:poweravg}
Assume \eqref{eq:Zhalf} and fix $1<A<84/67$. Put $\delta_A=1-67A/84$.
Outside a set of $O_A(\Pi(Q)Q^{-\delta_A})$ primes in
$(Q,2Q]$, one has simultaneously for $c=\mu,\lambda$ and
$\sqrt q<x\le q^A$
\[
 M_k(c;x,q)\ll_{k,A}\frac{x^{k/2}}{(\log\log q)^{k/4}} .
\]
The exceptional set can be chosen independently of $k$. Moreover,
\[
 \frac{1}{\Pi(Q)}\sum_{\substack{Q<q\le2Q\\q\ {\rm prime}}}
   \sup_{\sqrt q<x\le q^A}\frac{M_k(c;x,q)}{x^{k/2}}
   \ll_{k,A}(\log\log Q)^{-k/4}.
\]
Both assertions hold for each fixed $h(n)=g(n)n^{i\tau}$ with
$g\in\C$ and $\tau\in\R$, with implied constants and an exceptional
set that may also depend on $h$.
\end{corollary}

The key estimate is a fourth moment of the additive sum. We split
the Mellin integral into unit segments and shift each one as far
to the left as the nearby zeros permit. The fixed-modulus density
estimates of Montgomery and Chen--Gupta--Li meet at $5/7$, giving
a pointwise bound with exponent $67/84$ for the lower part of the
contour. For the remaining segments we also take a mean square
over rational approximations to the additive frequency.

\begin{lemma}\label{lem:fourierfourth}
Assume \eqref{eq:Zhalf}. For each fixed $h$ as in
Corollary~\ref{cor:poweravg} and every $\eps>0$ we have
\[
  \mathcal E_h(X)=\int_0^1\left|\sum_{n\le X}h(n)e(n\alpha)\right|^4
                      d\alpha
  \ll_{h,\eps} X^{109/42+\eps}\qquad(X\ge2).
\]
\end{lemma}

\begin{proof}
We begin with $h=\mu$ and write $F_X(\alpha)=\sum_{n\le X}\mu(n)e(n\alpha)$.
We may take $X$ to be a large integer. Put $\theta=67/84$ and fix
a small $\nu>0$.
The constants in $O(\nu)$ in the exponents below are absolute.
We choose $\nu$ sufficiently small in terms of $\eps$ at the end.

\medskip
\noindent\emph{Zero densities.}
Let $N(u,T,\chi)$ count the nontrivial zeros of $L(s,\chi)$ with
$\Re s\ge u$ and $|\Im s|\le T$, with multiplicity. We use the
following exponents on four closed intervals.
\[
 \begin{array}{c@{\qquad}c@{\qquad}l}
  \kappa & I_\kappa & f_\kappa(u)\\
  \midrule
  1 & [1/2,5/7]       & 3(1-u)/(2-u)\\
  2 & [5/7,\theta]    & 7(1-u)/3\\
  3 & [\theta,4/5]    & 3(1-u)/(3u-1)\\
  4 & [4/5,7/8]       & 2(1-u)
 \end{array}
\]
For $u\in I_\kappa$, $T\ge2$, $m\ge1$ and $R\ge1$ we have
\begin{equation}\label{eq:power-density}
 \begin{aligned}
 \sum_{\chi\bmod m} N(u,T,\chi)
   &\ll_\nu (mT)^{f_\kappa(u)+\nu} &&(1\le \kappa\le4),\\
 \sum_{c\le R}\ \sum_{\chi\bmod c}^{*}N(u,T,\chi)
   &\ll_\nu (R^2T)^{f_\kappa(u)+\nu} &&(\kappa=3,4),
 \end{aligned}
\end{equation}
where the star restricts the sum to primitive characters. For $\kappa=2$
we use the general modulus bound of Chen, Gupta and Li
\cite[Theorem~1.2]{CGL}. Up to a factor $(mT)^{o(1)}$, their bound is
\[
 (m^{7/3}T^2)^{1-u}+(mT)^{30(1-u)/13}\le 2(mT)^{7(1-u)/3}.
\]
The estimates for
$\kappa=1,3,4$ are due to Montgomery, Huxley and Jutila, respectively,
as recorded in \cite[p.~73, (6.10) and (6.12)]{Richert}. At a common
endpoint we may use either applicable row. In particular, both
estimates hold at $u=\theta$ with $f_3(\theta)$ and at $u=4/5$
with $f_4(4/5)$. For the latter endpoint see also
\cite[following (2.7)]{Pintz}.

\medskip
\noindent\emph{Rational approximation and character expansion.}
For each $\alpha\in[0,1)$ choose a reduced fraction $a/b$ and
$\xi\in\R$ such that
\[
  \alpha\equiv a/b+\xi/X\pmod 1,\qquad
  b\le\sqrt X,\qquad b(1+|\xi|)\ll\sqrt X .
\]
Dirichlet approximation with denominator bound $\lfloor\sqrt X\rfloor$
gives such a fraction. Use a fixed ordering to make a measurable
choice, taking $a$ modulo $b$. Group the frequencies according to
\[
 B\le b<2B,\qquad L\le1+|\xi|<2L,\qquad BL\ll\sqrt X ,
\]
where $B,L$ are powers of two. For $d=(n,b)$ put $m=b/d$ and
$Y=X/d$. Writing $n=dj$, we have $(j,m)=1$ and
$\mu(dj)=\mu(d)\mu(j)\ind_{(j,d)=1}$. Expanding $e(aj/m)$ on
the unit group modulo $m$ gives
\begin{equation}\label{eq:power-gauss}
 F_X(\alpha)=
  \sum_{d\mid b}\mu(d)\sum_{\chi\bmod m}
    \frac{\tau(\bar\chi)\chi(a)}{\varphi(m)}
    \sum_{\substack{j\le Y\\(j,d)=1}}\mu(j)\chi(j)e(\xi j/Y),
\end{equation}
where $\tau(\bar\chi)=\sum_{v\bmod m}\bar\chi(v)e(v/m)$.
If $\chi$ is induced by the primitive character $\chi^*$ of
conductor $c$, inclusion-exclusion gives
\[
 \tau(\bar\chi)
   =\mu(m/c)\overline{\chi^*(m/c)}\,\tau(\overline{\chi^*}),
 \qquad |\tau(\bar\chi)|\le\sqrt c .
\]
Indeed, on inserting $\sum_{l\mid(v,m/c)}\mu(l)$ into the sum
with $\overline{\chi^*}(v)$, the terms with $l<m/c$ vanish by
summation over residue classes modulo $c$. We retain the dependence
on $c$ for the mean square below.

\medskip
\noindent\emph{The Mellin kernel.}
Choose a smooth nonincreasing function $\rho$ on $(0,\infty)$
equal to one for $u\le1$ and zero for $u\ge1+X^{-2}$, with
$\rho^{(j_0)}(u)\ll_{j_0} X^{2j_0}$ for every integer $j_0\ge0$.
Since $dj$ and $X$ are integers, $\rho(j/Y)=\ind_{j\le Y}$. Put
\[
 W(s;\xi)=\int_0^\infty\rho(u)e(\xi u)u^{s-1}\,du,\qquad
 P_{\chi,d}(s)=\frac{1}{L(s,\chi)}
          \prod_{p\mid d}(1-\chi(p)p^{-s})^{-1}.
\]
By Mellin inversion the innermost sum in \eqref{eq:power-gauss} is
\[
  \frac{1}{2\pi i}\int_{2-i\infty}^{2+i\infty}
           Y^s P_{\chi,d}(s)W(s;\xi)\,ds .
\]
For $1/2+\nu\le v\le2$ we have
\begin{equation}\label{eq:power-kernel}
 |W(v+it;\xi)|\ll_\nu L^{-1/2},\qquad
 |W(v+it;\xi)|\ll |t|^{-1}\quad (|t|\ge100L).
\end{equation}
To prove the first bound, divide the integral into intervals
$U<u\le2U$ with $U$ running over powers of two up to $1$.
After writing $u=Uz$ the amplitude, apart from a factor $U^v$,
has bounded supremum and total variation on $[1,2]$. The phase is
$2\pi\xi Uz+t\log z$ up to a constant. When $|\xi|U\ge1$ and
$|t|\asymp|\xi|U$ use the second derivative estimate. If $|t|$
is much larger or much smaller than $|\xi|U$, the first derivative
is monotone and bounded away from zero by a constant times the
larger parameter. Together with the trivial estimate this gives
$O(U^v(1+|\xi|U)^{-1/2})$ on each interval. Summation gives the
first bound, and for $|t|\ge100L$ the first derivative estimate
gives $O(U^v/|t|)$ on every interval. Finally, integrating by
parts eight times with $u\,d/du$ gives
$W(2+it;\xi)\ll X^{16}|t|^{-8}$. Thus the part of the original
integral with $|t|>X^4$ is $O(X^{-10})$.

\medskip
\noindent\emph{Choice of contours.}
Fix a grid on $[1/2+\nu,7/8]$ with spacing at most $\nu$,
including both endpoints and the points $5/7,\theta,4/5$.
For each $\chi$ and each integer $-X^4\le j<X^4$, take the
smallest grid point $\sigma$ for which $L(s,\chi)$ has no zero in
\[
             \Re s>\sigma,\qquad |\Im s-j|\le5 .
\]
Such a point exists by \eqref{eq:Zhalf}. Move the segment at
heights $[j,j+1]$ to $\Re s=\sigma+\nu$. The pole of a principal
$L$-function is a zero of its reciprocal. No pole of the integrand
is crossed. At each common endpoint the horizontal pieces cancel
up to the segment joining the two new lines. Assign this connecting
segment to the larger of the two grid points, using the zero-free
region for the smaller one to bound the reciprocal on the segment.

On all these contours we have $|P_{\chi,d}(s)|\ll_\nu X^\nu$.
Indeed, for a nonprincipal character, centre a disc at $2+it$ and
use the branch of $\log L$ given at its centre by the Euler product.
The disc of radius $2-\sigma-\nu/4$ lies in the prescribed zero-free
region for each $t\in[j,j+1]$. Polynomial growth gives the upper
bound $\Re\log L=\log|L|\le C\log X$ there by partial summation and
the estimate $|\sum_{n\le y}\chi(n)|\le m$. Borel--Carath\'eodory gives
$|\log L|\ll_\nu\log X$ on the disc of radius $2-\sigma-\nu/2$,
whereas the Euler product gives $|\log L|\ll1$ on the disc of
radius $1/2$. The three-circles theorem therefore gives
$|\log L|=o_\nu(\log X)$ at radius $2-\sigma-\nu$ and inside it,
uniformly over the fixed grid. For the principal character apply
the same argument to $\zeta$ at $|t|\ge3$, using Euler summation
for polynomial growth. At bounded heights use compactness on the
finitely many zero-free rectangles for $1/\zeta$, which is regular
at $1$. All the extra Euler factors cost at most
$\prod_{p\mid b}(1-p^{-1/2})^{-2}\ll_\nu X^{\nu/2}$, as follows
by separating finitely many small primes. The end segments at
heights $\pm X^4$ extending back to $\Re s=2$ contribute
$O_\nu(X^{-2+\nu})$ each by \eqref{eq:power-kernel}. Since the sum
of the absolute character coefficients in \eqref{eq:power-gauss}
for fixed $d$ is at most $\sqrt m$, all truncation and endpoint
errors together are $O_\nu(X^{-1})$.

\medskip
\noindent\emph{Counting segments and bounding the lower part.}
For a fixed dyadic $L$ put the segments with $|j|\le200L$ in the
group $T=L$. Group the others by $T<|j|\le2T$, with $T$ starting
at $200L$ and doubling. For fixed $\sigma,T$ let $n_\chi$ be the
number of vertical segments in this group assigned to $\sigma$.
Each carries at most two connecting segments. The choices within
this group are independent of the value of $\xi$.

Unless $\sigma$ is the first grid point, let $\sigma_-$ be its
predecessor and choose $\kappa$ so that
$[\sigma_-,\sigma]\subset I_\kappa$. Put $f=f_\kappa(\sigma)$.
By minimality of $\sigma$, each segment counted by $n_\chi$ has a
zero with real part greater than $\sigma_-$ and imaginary part within $5$
of $j$. A zero is counted for at most eleven integers $j$. Applying
the first estimate of \eqref{eq:power-density} at $u=\sigma_-$ and
height $210T$, and using $f_\kappa(\sigma_-)=f+O(\nu)$, we obtain
\begin{equation}\label{eq:power-count}
 \sum_{\chi\bmod m}n_\chi\ll_\nu X^{O(\nu)}(mT)^f .
\end{equation}
The step ending at $\theta$ uses $f_2$. For the first
$\sigma>\theta$ we have $u=\sigma_-=\theta$ and use Huxley's exponent
$f_3(\theta)=17/39$ for both families in \eqref{eq:power-density}.
Likewise the step ending at $4/5$ uses $f_3$, and for the first
$\sigma>4/5$ we use Jutila's exponent $f_4(4/5)=2/5$ at $u=4/5$
for both families. Thus we compare exponents only within one row.
At the first grid point set $\kappa=1$ and $f=f_1(1/2+\nu)=1+O(\nu)$.
Then the trivial bound $O(mT)$ suffices for \eqref{eq:power-count}.

Fix $B,L,d,\sigma,T$ and let $G(\alpha)$ denote the corresponding
contribution to \eqref{eq:power-gauss}, set equal to zero outside
the chosen group of frequencies or if $d\nmid b$. Write
$J_\chi(\xi)$ for the sum of the integrals over the vertical
segments and their assigned connections in this group, including
the factor $1/(2\pi i)$ and before multiplication by the Gauss
coefficient. Thus, on the group with $d\mid b$,
\[
 G(\alpha)=\mu(d)\sum_{\chi\bmod m}
              \frac{\tau(\bar\chi)\chi(a)}{\varphi(m)}J_\chi(\xi).
\]
Each segment has length at most one and real part at most
$\sigma+\nu$. By \eqref{eq:power-kernel}, \eqref{eq:power-count}
and $\sqrt m/\varphi(m)\ll_\nu m^{-1/2+\nu}$ we obtain
\begin{equation}\label{eq:power-point}
 |G(\alpha)|\ll_\nu X^{O(\nu)}(X/d)^\sigma
        (BT/d)^{f-1/2} w_T,\qquad
 w_T=\begin{cases}1,&T=L,\\T^{-1/2},&T>L.\end{cases}
\end{equation}
For $T>L$ the bound is at most a constant times that for $T=L$,
since $f\le1$. For $\sigma\le\theta$ we have
\[
     \sigma+\tfrac12\max(f-1/2,0)\le\theta .
\]
Indeed, on $I_1$ the left side increases to
$5/7+\tfrac12(2/3-1/2)=67/84$. On $I_2$ it decreases with slope
$-1/6$ up to $11/14$, where $f_2=1/2$, and then equals $\sigma$.
As $BL\ll\sqrt X$ and $BL/d\gg1$, the terms with $\sigma\le\theta$
sum to $O_\nu(X^{\theta+O(\nu)})$ pointwise. At any given frequency
there are only $X^{o(1)}$ divisors of $b$, $O(\log X)$ height groups
and a fixed number of grid points.

\medskip
\noindent\emph{Mean square for the upper part.}
Now suppose $\sigma>\theta$, so $\kappa=3$ or $4$. We first show that
\begin{equation}\label{eq:power-mellin-square}
     \int_\R |J_\chi(\xi)|^2\,d\xi
      \ll_\nu X^{O(\nu)}Y^{2\sigma}n_\chi .
\end{equation}
In this integral we keep the segments fixed as $\xi$ varies over
$\R$. For $v=\Re s\ge 1/2+\nu$ the amplitude $\rho(u)u^{v-1}$
belongs to $L^1(0,\infty)\cap L^2(0,\infty)$, uniformly for $v\le2$.
Since the contours have finite length, we may expand $W(s;\xi)$,
interchange the integrals and apply Plancherel in $\xi$ with kernel
$e(\xi u)$. Write $y=\log u$. For the vertical segments the resulting
integral, up to an absolute constant, is
\[
 \int_\R \rho(e^y)^2e^{(2v-1)y}
    \left|\int_{\mathcal T_\chi}
        Y^{v+it}P_{\chi,d}(v+it)e^{ity}\,dt\right|^2dy,
 \qquad v=\sigma+\nu ,
\]
where $\mathcal T_\chi$ is a union of intervals of total length
$n_\chi$. The weight is bounded, so a second application of
Plancherel gives the desired bound for this part.

For the horizontal segments first apply Cauchy--Schwarz in the
real part $v$, extending each integrand by zero outside its own
segment. It suffices to bound, uniformly in $1/2+\nu\le v\le\sigma+\nu$,
\[
 \int_\R \rho(e^y)^2e^{(2v-1)y}
          \left|\sum_j a_j(v)e^{ijy}\right|^2dy .
\]
The distinct integers $j$ are the heights of the connections.
There are at most $2n_\chi$ of them, with
$|a_j(v)|\ll_\nu Y^{\sigma+\nu}X^\nu$ by the reciprocal bound.
Partition $y\le\log(1+X^{-2})$ into intervals of length $2\pi$.
The sum of the suprema of $e^{(2v-1)y}$ over these intervals is
$O_\nu(1)$, since $2v-1\ge2\nu$. Parseval on each period therefore
bounds the integral by $O_\nu(\sum_j|a_j(v)|^2)$. This proves
\eqref{eq:power-mellin-square}.

\medskip
\noindent\emph{Averaging over the numerators and conductors.}
For a given $b$ with $d\mid b$, enlarge the sum to all reduced
numerators $a\bmod b$ and extend each $\xi$-integral to $\R$.
The change of variables has $d\alpha=d\xi/X$. Since the projection
of the units modulo $b$ onto the units modulo $m=b/d$ is surjective,
orthogonality gives, for each fixed $\xi$,
\[
 \sum_{\substack{a\bmod b\\(a,b)=1}}
 \left|\sum_{\chi\bmod m}
     \frac{\tau(\bar\chi)\chi(a)}{\varphi(m)}J_\chi(\xi)\right|^2
 =\frac{\varphi(b)}{\varphi(m)^2}
      \sum_{\chi\bmod m}|\tau(\bar\chi)|^2 |J_\chi(\xi)|^2 .
\]
For $\chi$ of conductor $c_\chi$ its coefficient on the right is
$\ll_\nu X^{O(\nu)}d\,c_\chi/m$, since $\varphi(b)\le d\varphi(m)$.
Consequently \eqref{eq:power-mellin-square} yields
\[
 \int_0^1 |G(\alpha)|^2\,d\alpha
   \ll_\nu X^{2\sigma-1+O(\nu)}d^{1-2\sigma}
    \sum_{B/d\le m<2B/d}\ \sum_{\chi\bmod m}
             \frac{c_\chi}{m}n_\chi .
\]
An induced character and its primitive character have the same
zeros in $\Re s>0$, since the omitted Euler factors have zeros
only on $\Re s=0$. For each conductor $c$,
\[
  \sum_{\substack{B/d\le m<2B/d\\c\mid m}}\frac{c}{m}\ll1
\]
by writing $m=cj$. Every primitive character of conductor $c$
induces just one character modulo each such $m$, and the count
$n_\chi$ is unchanged by induction. Hence the double sum above is
bounded by a constant times the number of zeros counted at $u=\sigma_-$
and height $210T$ over primitive characters of conductor at most
$2B/d$. Since $[\sigma_-,\sigma]\subset I_\kappa$ with $\kappa=3$
or $4$, the second estimate of \eqref{eq:power-density} gives
\begin{equation}\label{eq:power-G-square}
 \int_0^1 |G(\alpha)|^2\,d\alpha
   \ll_\nu X^{2\sigma-1+O(\nu)}d^{1-2\sigma}
                  (B^2T/d^2)^f .
\end{equation}

Multiplying \eqref{eq:power-G-square} by the square of
\eqref{eq:power-point} gives
\[
 \begin{aligned}
 \int_0^1 |G(\alpha)|^4\,d\alpha
 &\ll_\nu X^{4\sigma-1+O(\nu)}
           d^{2-4\sigma-4f}B^{4f-1}T^{3f-1}w_T^2\\
 &\ll_\nu X^{4\sigma-3/2+2f+O(\nu)}d^{-5/2}.
 \end{aligned}
\]
Indeed $1/4\le f\le17/39$. For $T=L$ the factor in $B,T$ is
$(BL)^{4f-1}L^{-f}$, and for $T>L$ we have $T^{3f-2}\le1$.
In both cases $BL\ll\sqrt X$ suffices. Also $f\ge2(1-\sigma)$
on both intervals, so
\[
  2-4\sigma-4f\le4\sigma-6\le-5/2.
\]
On $I_3$ the derivative of $4\sigma-3/2+2f_3(\sigma)$ is
$4-12/(3\sigma-1)^2<0$. Thus for $\theta<\sigma\le4/5$,
\[
 4\sigma-3/2+2f\le 4\theta-3/2+2f_3(\theta)
                  =1399/546<109/42 .
\]
For $4/5<\sigma\le7/8$ we have $4\sigma-3/2+2f=5/2$.

Let $G_+$ denote the sum of the contributions with $\sigma>\theta$.
At a fixed $\alpha$ only $X^{o(1)}$ summands can be nonzero.
Apply H\"older's inequality at that point before integrating, so
that the cost of taking the fourth power of the sum is at most
$X^{o(1)}$ times the sum of fourth powers. The bound for each group
is summable in $d$, and there are $O_\nu((\log X)^3)$ choices of
$B,L,\sigma,T$. It follows that
$\int_0^1 |G_+(\alpha)|^4\,d\alpha\ll_\nu X^{1399/546+O(\nu)}$.
The estimate for the lower part gives
$|F_X-G_+|\ll_\nu X^{\theta+O(\nu)}$. Considering separately the cases
$|F_X|\le2|G_+|$ and $|F_X|>2|G_+|$ gives
\[
  |F_X|^4\ll_\nu |G_+|^4+X^{2\theta+O(\nu)}|F_X|^2 .
\]
Since $\int_0^1|F_X|^2\le X$ and $1+2\theta=109/42$, this proves
the lemma for $\mu$ on taking $\nu$ sufficiently small.

Finally, for $g\in\C$ use $g=\beta*\mu$ from \eqref{eq:beta}.
Minkowski's inequality and invariance of the integral under
$\alpha\mapsto d\alpha\bmod1$ give
\[
 \begin{aligned}
 \mathcal E_g(X)^{1/4}
   &\le\sum_{d\le X}|\beta(d)|\mathcal E_\mu(X/d)^{1/4}\\
   &\ll_{\eps} X^{109/168+\eps/4}
      \sum_{d\ge1}\frac{|\beta(d)|}{d^{109/168}}
   \ll_{g,\eps} X^{109/168+\eps/4}.
 \end{aligned}
\]
The series converges since $109/168>1/2$, and the estimate for
lengths in $[1,2]$ is immediate. This covers $g=\lambda$.
Partial summation for $h(n)=g(n)n^{i\tau}$ adds at most
$|\tau|\int_1^X\mathcal E_g(y)^{1/4}\,dy/y$ to the last norm bound
and proves the assertion for the stated twists.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:poweravg}]
Put $U=(2Q)^A$ and $H=\lfloor\exp(\sqrt{\ell}/2)\rfloor$.
Then $HU=o(Q^2)$ and $H\le\exp(\sqrt{\log x})$ for $x>\sqrt q$.
By \eqref{eq:maximal-average} and Lemma~\ref{lem:fourierfourth},
for each $\eps>0$ we have
\[
 \E_q V_q^2
  \ll_{h,A,\eps} \frac{H^3\ell^5}{Q^2}
      \sum_{\substack{Q/H\le N\le2U\\N=2^j}}N^{67/42+\eps/(2A)}
  \ll_{h,A,\eps} Q^{67A/42-2+\eps},
\]
since $H^3\ell^5=Q^{o(1)}$. As $67A/42-2=-2\delta_A<0$, we may
take $\eps=\delta_A/2$. Then $\E_q V_q^2\ll_{h,A}Q^{-3\delta_A/2}$,
so the proportion of primes with $V_q>1/H$ is at most
$H^2\E_q V_q^2\ll_{h,A}Q^{-\delta_A}$. On every remaining prime
the correction in \eqref{eq:corrected}, divided by $x$, is at most
$U/Q^2=o(1/H)$. Theorem~\ref{thm:criterion} applies simultaneously
to all the required lengths, and
$\log\log H=\tfrac12\log\log Q+O(1)$. The contribution of the
exceptional primes to the average of the supremum is a negative
power of $Q$ by \eqref{eq:bad-average}. Taking the union for
$\mu,\lambda$ gives a single exceptional set independent of $x$ and $k$.
\end{proof}

\section{A finite zero-free region and a twisted reciprocal moment}\label{sec:disc}

We first compare twisted second moments over the nonprincipal characters
with their Steinhaus counterparts. This is the step in the method of
Wang and Xu \cite{WX} described in \cite[Section~5, especially (5.1) and
footnote~5]{HarperICM}. We use a reciprocal moment on a single vertical
line. The contribution of the principal character will be estimated
separately.

Write $\E_{\chi\ne\chi_0}=(q-2)^{-1}\sum_{\chi\ne\chi_0}$ and put
\[
  \mathcal D_q(a,b;s_1,s_2)
   =\sum_{\substack{au=bv\\q\nmid abuv}}
      \frac{\mu(u)\mu(v)}{u^{s_1}v^{s_2}} .
\]
For $\Re s_1=\Re s_2=\sigma>1/2$ the series converges absolutely.
Indeed, on dividing $a,b$ by their greatest common divisor to obtain
$a',b'$, we have $(u,v)=(b'j,a'j)$.

\begin{hypothesis}\label{hyp:recip}
There are fixed $\delta\in(0,1/2)$, $\hbar\in(0,1/8)$ and $\omega>2\delta$
with the following property. Put $\sigma=1/2+\delta$ and $V=q^3$.
Uniformly for positive integers $a,b\le q^\hbar$ and
$\Re s_j=\sigma$, $|\Im s_j|\le V$, one has
\begin{equation}\label{eq:recipq}
  \E_{\chi\ne\chi_0}
    \frac{\chi(a)\overline{\chi(b)}}{L(s_1,\chi)L(s_2,\bar\chi)}
  =\mathcal D_q(a,b;s_1,s_2)+O(q^{-\omega}).
\end{equation}
The error constant is independent of $q,a,b,s_1,s_2$ as $q$ ranges
over the primes under consideration.
\end{hypothesis}

For sufficiently small $\delta$ and $\hbar$, Conjecture~2.3 of
\cite{WX} gives an error
$O_\delta((1+\max_j|\Im s_j|)^\delta q^{-\omega_0})$ with
$\omega_0>0$ independent of both parameters. To identify the random
main term, truncate the two reciprocal series in their Steinhaus
model. Orthogonality selects $au=bv$ with $q\nmid abuv$.
Each series converges in $L^2$ since $\sum_n n^{-2\sigma}<\infty$.
Cauchy--Schwarz therefore permits passage to the limit in the
expectation of their product, giving $\mathcal D_q$.
At heights up to $q^3$ the
error is $O_\delta(q^{3\delta-\omega_0})$, so $5\delta<\omega_0$
gives \eqref{eq:recipq} with $\omega=\omega_0-3\delta>2\delta$.
We impose the zero-free condition \eqref{eq:rect} separately.
Throughout these two sections the implied constants may depend on
the fixed parameters of the hypotheses.

\begin{lemma}\label{lem:strip}
Let $\mathcal L(s)=L(s,\chi)$ for a nonprincipal character modulo $q$
and $R=q$, or let $\mathcal L(s)=\zeta(s)$ and $R=T$.
Assume $R\ge2$ and put $V=R^3$ and $\sigma=1/2+\delta$ with $0<\delta<1/2$.
Suppose that $\mathcal L$ has no zeros in the region
$\Re s\ge 1/2+\delta/2$, $|\Im s|\le 3V$. For every $\eps>0$,
\[
  \frac{1}{|\mathcal L(u+iv)|}\ll_{\delta,\eps} R^\eps
   \qquad(\sigma\le u\le 2,\quad V/2\le |v|\le 2V).
\]
\end{lemma}

\begin{proof}
The closed disc about $s_0=2+iv$ of radius $r_*=3/2-\delta/2$
lies in the stated zero-free region, since $2V+r_*\le3V$.
In the zeta case it also avoids the pole at $1$, as
$|v|\ge V/2\ge4$. Choose the branch of $\log\mathcal L$ given
at $s_0$ by the Euler product.
Polynomial growth in this disc gives the one-sided bound
\[
  \Re\log\mathcal L(s)=\log|\mathcal L(s)|\le C_\delta\log R .
\]
For a nonprincipal character this follows by partial summation
using $|\sum_{n\le u}\chi(n)|\le q$. For $\zeta$ one may use
Euler summation. Since $\log\mathcal L(s_0)=O(1)$, the
Borel--Carath\'eodory theorem gives $|\log\mathcal L|\ll_\delta\log R$
on the disc of radius $r_1=3/2-3\delta/4$. On the disc of radius
$r_0=1/2$ the Euler product gives $|\log\mathcal L|\ll 1$.
Hadamard's three-circles theorem at radius $3/2-\delta$ now gives
$|\log\mathcal L|\ll_\delta(\log R)^{\theta_\delta}$ for some
$\theta_\delta<1$. This last disc contains the entire segment in
the statement. Exponentiation proves the result.
\end{proof}

\subsection{Truncating the convolution and the Perron kernel}
Fix $g\in\C$ and $c\in\{\mu,\lambda\}$. Write $g=\beta*c$, where
$*$ denotes Dirichlet convolution. For $c=\mu$ we take $\beta=g*1$
as in \eqref{eq:beta}. For $c=\lambda$ the inverse of the local series
$(1+z)^{-1}$ is $1+z$, so $\beta(p^j)=g(p^j)+g(p^{j-1})$ for $j\ge1$.
In either case $\beta(p)=0$ outside a fixed finite set of primes,
$|\beta(p^j)|\le j+1$, and both series in \eqref{eq:beta} converge for
$\sigma>1/2$.

For $1\le Y\le x$ and a completely multiplicative $z$, put
\[
  S^{(Y)}(z)=\sum_{d\le Y}\beta(d)z(d)
        \sum_{m\le x/d}c(m)z(m),\qquad
  v_Y(n)=\sum_{\substack{d\mid n\\d>Y}}\beta(d)c(n/d).
\]
Then $S_g(x;z)-S^{(Y)}(z)=\sum_{n\le x}v_Y(n)z(n)$.
Writing $[d,e]$ for the least common multiple, we obtain
\begin{equation}\label{eq:conv-tail}
 \begin{aligned}
   \sum_{n\le x}|v_Y(n)|^2
    &\le x\sum_{d,e>Y}\frac{|\beta(d)\beta(e)|}{[d,e]}\\
    &\le xY^{-1/4}
       \sum_{d,e\ge1}\frac{(de)^{1/8}|\beta(d)\beta(e)|}{[d,e]}
      \ll_g xY^{-1/4}.
 \end{aligned}
\end{equation}
Indeed, the first inequality counts common multiples of $d,e$.
The last double sum has an Euler product whose local terms are
$|\beta(p^i)\beta(p^j)|p^{(i+j)/8-\max(i,j)}$ for $i,j\ge0$.
For $m=\max(i,j)\ge1$ their sum at fixed $m$ is
$O((m+1)^3p^{-3m/4})$. Outside the exceptional set the terms
with $m=1$ vanish, so the local factor is $1+O(p^{-3/2})$.
The remaining finitely many factors are finite as well.
This avoids a loss of $x^\eps$ when $Y$ grows more slowly than
any fixed power of $x$.

For $d\le Y$ put $y_d=\lfloor x/d\rfloor+1/2$. With
$1/2<\sigma<1$ and $V=R^3$, define
\[
  w_{d,m}=\frac{1}{2\pi i}\int_{\sigma-iV}^{\sigma+iV}
       \left(\frac{y_d}{m}\right)^w\frac{dw}{w} .
\]
The truncated Perron kernel satisfies
\[
  |w_{d,m}-\ind_{m\le x/d}|
   \ll_\sigma \frac{(y_d/m)^\sigma}{V|\log(y_d/m)|},
  \qquad
  \sum_{m\ge1}|w_{d,m}-\ind_{m\le x/d}|^2
   \ll_\sigma \frac{y_d^2}{V^2}.
\]
For the first estimate integrate the two tails of the Perron integral
by parts. For the second, when $y_d/2<m<2y_d$, the squared error is
$O_\sigma(y_d^2/(V^2|m-y_d|^2))$ and $y_d$ is a half-integer.
Outside this interval the total is
$O_\sigma(V^{-2}y_d^{2\sigma}\sum_{m\ge1}m^{-2\sigma})$.

Let $f$ be a Steinhaus random multiplicative function. We shall use
$z=f$ or $z=f^*$, where $f^*(n)=f(n)\ind_{q\nmid n}$. Put
\[
  W(z)=\sum_{d\le Y}\beta(d)z(d)
              \sum_{m\ge1} c(m)z(m)w_{d,m}.
\]
The inner series converge in $L^2$. By orthogonality for each $d$
and then Minkowski's inequality,
\[
 \|W(z)-S^{(Y)}(z)\|_2
   \ll_\sigma \frac{x}{V}\sum_{d\le Y}\frac{|\beta(d)|}{d}
   \ll_{g,\sigma} \frac{x}{V}.
\]
We shall repeatedly use the consequence of Cauchy--Schwarz
\[
  \big|\E U(|A|^2-|B|^2)\big|
   \le \|A-B\|_2(\|A\|_2+\|B\|_2)
   \qquad (|U|\le 1).
\]

\subsection{The nonprincipal average and the principal character}
\begin{proof}[Proof of Theorem~\ref{thm:disc} for $g\in\C$]
Take $c=\mu$, $Y=q^{\hbar/2}$, $H=\exp((\log x)^{1/3})$ and
$V=q^3$. On the character side use the probability measure
$\E_{\chi\ne\chi_0}$, and on the random side take $z=f^*$.
Since $x<q$, character orthogonality bounds the nonprincipal mean
square of a polynomial of length $x$ by $(q-1)/(q-2)$ times
the sum of the squared moduli of its coefficients. The corresponding
random mean square equals this sum. Thus \eqref{eq:conv-tail} gives
on both sides
\[
  \|S_g(x;z)-S^{(Y)}(z)\|_2\ll_g \sqrt{x}\,Y^{-1/8},
  \qquad \|S_g(x;z)\|_2\ll\sqrt{x}.
\]

For $\chi\ne\chi_0$ set
\[
   I_d(\chi)=\frac{1}{2\pi i}
       \int_{\sigma-iV}^{\sigma+iV}\frac{y_d^w}{wL(w,\chi)}\,dw,
   \qquad I(\chi)=\sum_{d\le Y}\beta(d)\chi(d)I_d(\chi).
\]
Apply the truncated Perron formula on $\Re w=1+1/\log y_d$ to
the inner M\"obius sum. As in \cite[(2.9)]{WX}, the error is
$O((x/d)\log(2x)/V)$. Indeed, $x/Y\to\infty$ and $y_d$ is a
half-integer. For $y_d/2<m<2y_d$ we sum $O(y_d/(V|m-y_d|))$.
Absolute convergence gives the same total bound elsewhere.
By \eqref{eq:rect} we can move to $\Re w=\sigma$ without crossing a
pole. Lemma~\ref{lem:strip} bounds the horizontal integrals by
$O_\eps((x/d)q^\eps/V)$. Summing with weights $\beta(d)\chi(d)$
and absorbing the logarithm gives
\[
  |S^{(Y)}(\chi)-I(\chi)|\ll_{g,\eps} xq^\eps/V .
\]

Let $a,b\le H$ be coprime. On expanding
$\E_{\chi\ne\chi_0}\chi(a)\overline{\chi(b)}|I(\chi)|^2$,
the twists are $ad,be\le HY\le q^\hbar$ for large $q$.
Use \eqref{eq:recipq} with $s_1=w$, $s_2=\bar v$, where $v$
is the variable of integration in the conjugated factor.
Since $y_d\asymp x/d$ and $\int_{-V}^V|\sigma+it|^{-1}\,dt\ll\log V$,
the integrated error is
\begin{equation}\label{eq:recip-integrated}
 \ll q^{-\omega} x^{2\sigma}\log^2 V
  \left(\sum_{d\le Y}|\beta(d)|d^{-\sigma}\right)^2
 \ll_g xq^{-(\omega-2\delta)}\log^2 q .
\end{equation}
For each $d,e$ the diagonal series is absolutely convergent, so
its integral can be evaluated termwise. The terms have
$adm=ben$, $q\nmid abdemn$, and kernel $w_{d,m}\overline{w_{e,n}}$.
Consequently the entire diagonal contribution is precisely
$\E_f f^*(a)\overline{f^*(b)}|W(f^*)|^2$.
The preceding $L^2$ estimates, \eqref{eq:recip-integrated} and
$\omega>2\delta$ now give, for some $\rho>0$,
\[
 \E_{\chi\ne\chi_0}\chi(a)\overline{\chi(b)}|S_g(x;\chi)|^2
   =d_g(a,b;x)+O_g(xq^{-\rho}).
\]
Here $f^*$ agrees with $f$ on the indices of the original sum and
on $a,b$, so the random diagonal is indeed the one in \eqref{eq:identity}.

To restore the principal character we multiply this identity by
$(q-2)/(q-1)$ and add $|\sum_{n\le x}g(n)|^2/(q-1)$.
Subtracting $d_g(a,b;x)$ and using $|d_g(a,b;x)|\le x$ gives
\begin{equation}\label{eq:principal}
 |D_{q,g}(a,b;x)|\ll_g xq^{-\rho}+\frac{x}{q}
        +\frac{1}{q-1}\left|\sum_{n\le x}g(n)\right|^2 .
\end{equation}
At the present value of $H$ a fixed power of $\log x$ would not
give enough saving in the last term when $x\asymp q$.
Use the classical bound
$\sum_{m\le u}\mu(m)\ll u\exp(-c_0\sqrt{\log u})$
for some $c_0>0$ \cite[Chapter~6]{MV}.
Splitting the convolution $g=\beta*\mu$ at $d=\sqrt{x}$ gives,
for some $c_1>0$,
\[
 \left|\sum_{n\le x}g(n)\right|
 \ll x e^{-c_1\sqrt{\log x}}\sum_{d\ge1}\frac{|\beta(d)|}{d}
       +x^{7/8}\sum_{d\ge1}\frac{|\beta(d)|}{d^{3/4}} .
\]
Both sums converge by \eqref{eq:beta}. Since $x<q$, the right-hand
side of \eqref{eq:principal} is $O_g(x/H)$ uniformly in $a,b$.
Theorem~\ref{thm:criterion} now gives \eqref{eq:disc}.
\end{proof}

\subsection{Twists and local factors}
\begin{proof}[Proof of the extensions in Theorem~\ref{thm:disc}]
For any coefficient sequence $h$ and any character $\psi$ modulo $q$,
the map $\chi\mapsto\chi\psi$ permutes all the characters.
Hence $M_k(h\psi;x,q)=M_k(h;x,q)$.

Let $\widetilde g$ be multiplicative and agree with $g$ away from a
fixed finite set $\mathcal P$ of Euler factors. Suppose that
$|\widetilde g(p^j)|\le B$ for $p\in\mathcal P$ and $j\ge1$.
Choose $g_1$ equal to $g$ off $\mathcal P$ with local factors
$(1+z)^{-1}$ on $\mathcal P$. Then $g_1\in\C$ and
$\widetilde g=\gamma*g_1$, where the local series of $\gamma$ is
$(1+z)\sum_{j\ge0}\widetilde g(p^j)z^j$ on $\mathcal P$ and $1$
elsewhere. In particular $|\gamma(p^j)|\le2\max(1,B)$ and
$\sum_d|\gamma(d)|d^{-1/4}\ll_{\mathcal P,B}1$.

Put $s=\max(1,k)$ and $B_0(y)=\sqrt y/(\log\log(10y))^{1/4}$.
Use \eqref{eq:disc} for $g_1$ above $\sqrt q$ and
\cite[Theorem~3]{Harper23} up to $\sqrt q$. With the norm taken
over all characters these estimates give
$\|S_{g_1}(y;\chi)\|_s\ll_{g,\mathcal P,s}B_0(y)$ for $1\le y<q$.
Minkowski's inequality gives
\[
  \|S_{\widetilde g}(y;\chi)\|_s
   \ll_{g,\mathcal P,s}\sum_{d\le y}|\gamma(d)|B_0(y/d)
   \ll_{g,\mathcal P,s,B} B_0(y).
\]
For $d\le\sqrt y$ the two double logarithms are comparable.
For $d>\sqrt y$ use $d^{-1/2}\le y^{-1/8}d^{-1/4}$.
By partial summation the $L^s$ norm after twisting by $n^{i\tau}$
is bounded by a constant times
\[
    B_0(x)+|\tau|\int_1^x B_0(y)\,\frac{dy}{y}
     \ll (1+|\tau|)B_0(x).
\]
The last estimate follows by splitting the integral at $\sqrt x$.
Since the character average is a probability measure, H\"older's
inequality gives $\E_\chi |S|^k\le\|S\|_s^k$ for $k\le s$.
\end{proof}

For the continuous average, twisting by $n^{i\tau}$ translates the
interval by $\tau$. If $|h(n)|\le B$, the change in the moment
is at most
\[
   \frac{2|\tau|B^k x^k}{T}
    =o\left(\frac{x^{k/2}}{(\log\log x)^{k/4}}\right)
      \qquad(x\le T)
\]
for fixed $\tau,B$ and $0<k<2$. Thus an upper bound at the scale
\eqref{eq:scale} for a single length $x\le T$ also holds on the
translated interval $[\tau,T+\tau]$.

\section{A reciprocal-zeta hypothesis for the continuous upper bound}\label{sec:cont}

\begin{proof}[Proof of Theorem~\ref{thm:cont}]
Let $c$ be either weight for which \eqref{eq:recipT} holds, and
fix $g\in\C$. Use the decomposition $g=\beta*c$ from
Section~\ref{sec:disc}. With $H=\exp((\log x)^\eta)$ and $V=T^3$,
take
\[
     Y=H^{1/2},\qquad K=H^{1/32}.
\]
The choice of $K$ leaves room for both convolution variables in
the original twist range. By the mean value theorem for Dirichlet
polynomials (see \cite[Section~1]{Harper23}) and \eqref{eq:conv-tail},
\[
 \frac1T\int_0^T|S_g(x;z_t)-S^{(Y)}(z_t)|^2\,dt
 \ll (1+x/T)\sum_{n\le x}|v_Y(n)|^2
 \ll_g xY^{-1/4}.
\]
The same bound holds in the Steinhaus model by orthogonality.
In both families $\|S_g-S^{(Y)}\|_2\ll_g\sqrt x\,Y^{-1/8}$ and
$\|S_g\|_2\ll\sqrt{x}$. Thus Cauchy--Schwarz bounds the cost of
replacing $S_g$ by $S^{(Y)}$ in each twisted second moment by
$O_g(xY^{-1/8})$.

For $d\le Y$ and $0\le t\le T$ define
\[
 J_d(t)=\frac{1}{2\pi i}\int_{\sigma-iV}^{\sigma+iV}
         F_c(w-it)y_d^w\,\frac{dw}{w},
 \qquad J(t)=\sum_{d\le Y}\beta(d)d^{it}J_d(t).
\]
On $\Re w=1+1/\log y_d$ the truncation error is
$O((x/d)\log(2x)/V)$ uniformly in $t$, since $|c(m)m^{it}|\le1$.
The zero-free rectangle in Theorem~\ref{thm:cont} permits the shift
to $\Re w=\sigma$. The pole of $\zeta$ gives a zero of $1/\zeta$,
and for $c=\lambda$ the factor $\zeta(2(w-it))$ is bounded by
$\zeta(2\sigma)$. On both horizontal edges we have
$V-T\le|\Im(w-it)|\le V+T$. Lemma~\ref{lem:strip} and
$\sum_d|\beta(d)|/d<\infty$ therefore give
\[
  |S^{(Y)}(z_t)-J(t)|\ll_{g,\eps}xT^\eps/V.
\]
Since $|S^{(Y)}(z_t)|\le x\sum_d|\beta(d)|/d$, the change in the
twisted second moment is $O_{g,\eps}(x^2T^\eps/V)$ for small $\eps>0$.

Fix coprime $a,b\le K$. The twists arising in
$T^{-1}\int_0^T(a/b)^{it}|J(t)|^2\,dt$ have the form
$(ad,be)$ with $ad,be\le KY=H^{17/32}\le H$. Cancelling the common factor
leaves both the ratio and the diagonal equation $adm=ben$ unchanged.
Apply \eqref{eq:recipT} to the two integrals with variables $w,v$.
As in \eqref{eq:recip-integrated}, the total integrated error is
\[
  \ll T^{-\omega}x^{1+2\delta}\log^2 V
     \left(\sum_{d\le Y}|\beta(d)|d^{-\sigma}\right)^2
  \ll_g xT^{-(\omega-2\delta)}\log^2 T .
\]
The diagonal for $d,e$ is absolutely convergent. Its terms
$m^{-w}n^{-\bar v}$ give the kernel $w_{d,m}\overline{w_{e,n}}$.
Including the convolution coefficients, the integrated main term is
\[
  \sum_{d,e\le Y}\beta(d)\overline{\beta(e)}
    \sum_{adm=ben} c(m)\overline{c(n)}w_{d,m}\overline{w_{e,n}}
   =\E_f f(a)\overline{f(b)}|W(f)|^2 .
\]
By the kernel estimate in Section~\ref{sec:disc}, replacing $W(f)$
by $S^{(Y)}(f)$ costs $O_g(x^{3/2}/V+x^2/V^2)$.
Restoring the two convolution tails and using \eqref{eq:identity}
now gives, for some $\rho>0$,
\[
  |D^t_{T,g}(a,b;x)|
     \ll_g xY^{-1/8}+xT^{-\rho}
     \ll_g x/K .
\]
Indeed, $\omega>2\delta$ gives a power saving after integration,
$Y^{-1/8}=H^{-1/16}=K^{-2}$ and $K=T^{o(1)}$.
Apply Theorem~\ref{thm:criterion} with $K$ in place of $H$.
Since $\log\log K=\eta\log\log x-\log 32$, this gives the
asserted bound for every fixed $g\in\C$, including $g=c$.
\end{proof}

\section{Lower bounds for individual and averaged parameters}\label{sec:lower}

\subsection{Second and fourth moments}
\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Write $A_k$ for either moment and $R$ for the corresponding
parameter $q$ or $T$. We first show that $A_2\asymp x$ for
$1\le x<q$ in the character family and $1\le x\le T$ in the
continuous family. For characters this follows from orthogonality
and the fact that $|h(n)|=1$ on squarefree integers.
For the continuous average the upper bound follows from the Montgomery--Vaughan
mean value theorem in the form recalled in \cite[\S1, p.~3]{Harper23}.

We prove the continuous lower bound on $[T/2,T]$. Fix a nonnegative
$w\in C_c^\infty((1/2,1))$ of integral one and write
\[
 \E_w F=\frac1T\int_{\R}F(t)w(t/T)\,dt,\qquad
 \widehat w(v)=\int_{\R} w(u)e^{iuv}\,du .
\]
Put $S_y=S_h(y;z_t)$ and $y=\lfloor c_0x\rfloor$, with $c_0>0$ a small
constant. For each $n\le y$ we have
\[
 \sum_{\substack{m\le x\\m\ne n}}
 \left|\widehat w\bigl(T\log(m/n)\bigr)\right|
 \ll_w (y/T)^3+xT^{-3}.
\]
Indeed, $|\widehat w(v)|\ll_w(1+|v|)^{-3}$, and $|\log(m/n)|$ is at least
$|m-n|/(2n)$ for $n/2<m<2n$ and at least $\log 2$ elsewhere. Thus
\[
 \E_w S_x\overline{S_y}
 =\sum_{n\le y}|h(n)|^2+O_w(yc_0^3+yxT^{-3}).
\]
The sum on the right is at least $(6/\pi^2+o(1))y$. Choosing $c_0$ small
enough gives $|\E_w S_x\overline{S_y}|\gg y$. The same kernel bound gives
$\E_w|S_y|^2\ll y$. Cauchy--Schwarz and the boundedness of $w$ now give
\[
T^{-1}\int_{T/2}^T |S_x|^2\,dt\gg \E_w|S_x|^2\gg y\gg x .
\]
For bounded $x$, use the kernel estimate with $y=\lfloor x\rfloor$.
The off-diagonal is $o(1)$ as $T\to\infty$, and the term $n=1$
alone contributes one to the diagonal. For bounded $T$, rescale $t=Tu$ and use
compactness of the coefficients with $h(1)=1$, $|h(n)|\le1$.
For each of the finitely many possible lengths, linear independence
of the exponentials $e^{iTu\log n}$ on $[1/2,1]$ gives a positive
minimum for the integral over the compact parameter set.

To treat both fourth moments, let
\[
 N_x(m)=\#\{(a,b,c,d)\in\N^4:a,b,c,d\le x,\ ab-cd=m\}.
\]
Write $a=gu$, $c=gv$ with $(u,v)=1$, and put $j=\max(u,v)$.
If $m=0$ then $b=vw$, $d=uw$ for some $w\in\N$. There are at most
$2j$ choices of $(u,v)$ for each $j$, and $g,w\le x/j$. Hence
\[
 N_x(0)\le \sum_{j\le x}2j(x/j)^2\ll x^2\log(2x).
\]
If $m\ne0$ then $g\mid m$, and the solutions of $ub-vd=m/g$ lie in an
arithmetic progression with step $(v,u)$. At most $1+x/j$ of them lie in
$[1,x]^2$. Consequently
\[
 N_x(m)\le\sum_{\substack{g\mid |m|\\g\le x}}\sum_{j\le x/g}2j(1+x/j)
 \ll x^2\sum_{\substack{g\mid |m|\\g\le x}}\frac1g .
\]
For $m\ge1$ write $\sigma_{-1}(m)=\sum_{g\mid m}g^{-1}$. We use
$\sum_{m\le y}\sigma_{-1}(m)=\sum_{g\le y}g^{-1}\lfloor y/g\rfloor
\le\zeta(2)y$.

In the character average orthogonality imposes $ab-cd=mq$. As $g\le x<q$,
the condition $g\mid mq$ implies $g\mid m$. Using $|h|\le1$, we obtain
\[
 M_4(h;x,q)\le N_x(0)+2\sum_{1\le m\le x^2/q}N_x(mq)
 \ll x^2\log(2x)+x^4/q .
\]
For the continuous average take a nonnegative $W\in C_c^\infty(\R)$ with
$W\ge1$ on $[0,1]$. Majorize the integral by its counterpart over $\R$
with weight $W(t/T)$ and expand. Since $|\widehat W(v)|\ll_W(1+|v|)^{-2}$
and $|\log(ab/cd)|\ge |ab-cd|/x^2$, we get
\[
 Z_4(h;x,T)\ll_W x^2\log(2x)
    +x^2\sum_{m\ge1}\frac{\sigma_{-1}(m)}{(1+Tm/x^2)^2}
 \ll_W x^2\log(2x)+x^4/T .
\]
Indeed, with $Y=x^2/T$, partial summation bounds the series by
$(2\zeta(2)/Y)\int_0^\infty u(1+u/Y)^{-3}\,du=\zeta(2)Y$.
H\"older's inequality gives
\[
 A_k\ge \frac{A_2^{(4-k)/2}}{A_4^{(2-k)/2}}
 \gg_k \frac{x^{k/2}}{(\log(2x)+x^2/R)^{(2-k)/2}},
\]
as asserted in \eqref{eq:lower}. This includes the bound $A_k\gg_k x^{k-1}$
obtained directly from $|S_h|\le x$, since $x\le R$.

\medskip
\noindent\emph{The character bound in \eqref{eq:pointwise}.}
Give $\mathbb F_q^\times$ normalized counting measure, and represent its
elements by $1,\ldots,q-1$. Put $F(n)=h(n)\ind_{n\le x}$.
We show that the largest $K\asymp_\eta\sqrt q$ character coefficients
of $F$ leave a positive proportion of its squared norm unaccounted for.

For $x\le(1-\eta)q$, fix a nonnegative $w_\eta\in C_c^\infty((1-\eta,1))$
of integral one and set $V(n)=w_\eta(n/q)$. Then $VF=0$, and for all
characters $\chi,\psi$ modulo $q$,
\[
 \langle V\chi,\psi\rangle
   =\ind_{\chi=\psi}+O_\eta(q^{-1/2}).
\]
On the diagonal the Riemann sum has error $O_\eta(q^{-1})$. Off the
diagonal, expand the periodic extension of $w_\eta$ into its absolutely
convergent Fourier series. For each integral frequency $j$ the sum
$\sum_{n=1}^{q-1}(\chi\overline\psi)(n)e(jn/q)$ has modulus at most
$\sqrt q$ by the Gauss sum formula, and the inner product has the
normalizing factor $1/(q-1)$.

For $h=\mu$ and any $x<q$, choose instead a fixed nonnegative
$w_0\in C_c^\infty((0,1))$ of integral one and put
$V(n)=4w_0(n/q)\ind_{4\mid n}$. Again $VF=0$, since $\mu(4m)=0$.
For odd $q$, writing $n=4m$ expresses the inner product as
\[
 \frac{(\chi\overline\psi)(4)}{q-1}
 \sum_{m=1}^{q-1}4w_0(4m/q)(\chi\overline\psi)(m).
\]
The function $u\mapsto4w_0(4u)$ on $[0,1]$ has integral one and a smooth
periodic extension. The same estimate follows with an absolute constant.

For any linear combination $P$ of at most $K$ characters, the sum of
the absolute values of its coefficients is at most $\sqrt K\|P\|_2$.
Expanding the quadratic form gives
\[
 \big|\langle VP,P\rangle-\|P\|_2^2\big|
 \ll_\eta Kq^{-1/2}\|P\|_2^2.
\]
Take $K=\lfloor c_\eta\sqrt q\rfloor$ with $c_\eta>0$ sufficiently small,
and suppose first that $q$ is large enough that $K\ge1$. Then
\[
 \tfrac12\|P\|_2^2\le\langle VP,P\rangle
   =\langle V(P-F),P-F\rangle
   \le\|V\|_\infty\|P-F\|_2^2.
\]
Let $P$ be the orthogonal projection onto the $K$ characters for which
$|\langle F,\chi\rangle|$ is largest, breaking ties arbitrarily.
Pythagoras and the squarefree count give
\[
 \|F-P\|_2^2\gg_\eta\|F\|_2^2
   =\frac1{q-1}\sum_{n\le x}|h(n)|^2\gg\frac{x}{q-1}.
\]
Since $\langle F,\chi\rangle=S_h(x;\overline\chi)/(q-1)$, the remaining
characters contribute $\gg_\eta x$ to $M_2$. By the ordering and
$M_2\le x$, each remaining sum has squared modulus at most
$(q-1)x/K\ll_\eta x\sqrt q$. It follows that
\[
 x\ll_{\eta,k}(x\sqrt q)^{(2-k)/2}M_k(h;x,q),
\]
which proves the first bound in \eqref{eq:pointwise}. In the M\"obius
case all choices and constants are independent of $\eta$. For the
finitely many smaller primes use $M_k\ge x^{k-2}M_2\gg x^{k-1}$.

\medskip
\noindent\emph{The continuous bound in \eqref{eq:pointwise}.}
It suffices to take $T=x$. Indeed, a translation by $t_0$ replaces
$h(n)$ by the admissible weight $h(n)n^{it_0}$, and the
$\lfloor T/x\rfloor$ complete intervals of length $x$ cover at least
half of $[0,T]$. Write $S(t)=S_h(x;z_t)$ and retain the smooth weight
$w$ and the average $\E_w$ above, now with $T=x$. We have
$\int_0^x|S(t)|^2\,dt\ll x^2$.

Fix a nonnegative $\Phi\in C_c^\infty((1,2))$ of integral one.
For a large constant $L$ to be chosen, put
\[
 b_n=\frac1n\Phi\left(\frac{\log(x/n)}L\right),\qquad
 I(t)=\sum_{n\ge1} b_n h(n)n^{it}.
\]
The support lies in $xe^{-2L}<n<xe^{-L}$. For fixed $L$, partial
summation with the squarefree counting formula gives
\[
 \sum_n b_n=L+o_L(1),\qquad
 \sum_n b_n|h(n)|^2\ge \sum_n b_n\mu^2(n)
   =\frac6{\pi^2}L+o_L(1).
\]
Here the integral of $v^{-1}\Phi(\log(x/v)/L)$ over $v>0$ is $L$.
For each $n$ in the support, the kernel estimate at the start of the
proof gives
\[
 \sum_{\substack{m\le x\\m\ne n}}
    |\widehat w(x\log(m/n))|\ll_w e^{-3L}+x^{-2}.
\]
Consequently $|\E_w S\overline I|\ge cL$ for an absolute $c>0$,
once $L$ is sufficiently large and $x$ is sufficiently large in terms
of $L$. Also $\sum_n b_n^2\ll_L x^{-1}$, so the mean value theorem
gives $\int_0^x|I(t)|^2\,dt\ll_L1$.

We need a bound on smaller measurable sets with explicit dependence on
$L$. For $|u|\le x$ we claim that
\[
 K(u):=\sum_{n\ge1}b_n n^{iu}
    =x^{iu}L\widehat\Phi(-Lu)+O_L(x^{-1/2}),
 \qquad \widehat\Phi(v)=\int_{\R}\Phi(y)e^{ivy}\,dy .
\]
To see this, extend $B(z)=z^{-1}\Phi(-\log z/L)$ by zero to $z\le0$.
Poisson summation gives
\[
 K(u)=x^{iu}\sum_{j\in\Z}\int_0^\infty
       B(z)\exp\big(i(u\log z-2\pi jxz)\big)\,dz .
\]
The substitution $y=-\log z/L$ gives the claimed main term at $j=0$.
For $j\ne0$, if $|j|>2e^{2L}$ or $|u|\le\pi xe^{-2L}$, the absolute
value of the phase derivative is at least $\pi |j|x$ on the support.
The next two derivatives are $O_L(x)$, so two integrations by parts
give $O_L((|j|x)^{-2})$ for each such integral. For the remaining
$O_L(1)$ frequencies the second derivative has modulus
$|u|/z^2\gg_L x$ on $e^{-2L}<z<e^{-L}$. The second derivative test,
with the fixed smooth amplitude $B$, gives $O_L(x^{-1/2})$ per
frequency. This proves the claim.

For a measurable $E\subset[0,x]$ let
$\mathcal T:\ell^2(\N)\to L^2(E,dt)$ be given by
$(\mathcal T a)(t)=\sum_n\sqrt{b_n}a_n n^{it}$.
The kernel of $\mathcal T\mathcal T^*$ is $K(t-s)$. Its absolute row
and column integrals are at most
\[
 \int_\R L|\widehat\Phi(-Lu)|\,du+C_L|E|x^{-1/2}
 =\|\widehat\Phi\|_1+C_L|E|x^{-1/2}.
\]
By Schur's test this bounds $\|\mathcal T\|^2$. Taking
$a_n=\sqrt{b_n}h(n)$ and using $\sum_n b_n\le 2L$ yields
\[
 \int_E|I(t)|^2\,dt\le
 2L\big(\|\widehat\Phi\|_1+C_L|E|x^{-1/2}\big).
\]

Take $E=\{t\in[0,x]:|S(t)|>A x^{3/4}\}$, so $|E|\ll\sqrt x/A^2$.
Cauchy--Schwarz now gives
\[
 |\E_w\ind_E S\overline I|
 \le \frac{\|w\|_\infty}{x}
   \left(\int_0^x|S|^2\,dt\right)^{1/2}
   \left(\int_E|I|^2\,dt\right)^{1/2}
 \le C\sqrt L\,(1+C'_L/A^2)^{1/2},
\]
where $C$ is independent of $L,A$. First fix $L$ large enough that
$2C\sqrt L\le cL/2$, and then take $A$ large enough in terms of $L$
that the last factor is at most $2$. Thus
$|\E_w\ind_{E^c}S\overline I|\ge cL/2$, where $E^c=[0,x]\setminus E$.
A second application of Cauchy--Schwarz, now with
$\int_0^x|I|^2\,dt\ll_L1$, gives
\[
 x^2\ll\int_{E^c}|S|^2\,dt
 \le (Ax^{3/4})^{2-k}\,x Z_k(h;x,x).
\]
This gives $Z_k(h;x,x)\gg_k x^{k/2-(2-k)/4}$. For bounded $x\ge1$,
the integral of $|S|^k$ over $[0,1]$ has a positive lower bound for
each fixed number of terms. Indeed the coefficients lie in the compact
set given by $h(1)=1$ and $|h(n)|\le1$, and the exponentials with
distinct frequencies $\log n$ are linearly independent. This completes
the proof of \eqref{eq:pointwise}.

\medskip
\noindent\emph{Lower bounds from zero-free regions.}
Now let $h\in\C$ and assume the corresponding zero-free region of
\eqref{eq:finite}. By \eqref{eq:beta} the Dirichlet series for $h(n)\chi(n)$
is $(\sum_d\beta(d)\chi(d)d^{-s})/L(s,\chi)$ for $\Re s>1$, where the
numerator is bounded on each half-plane $\Re s\ge1/2+\eta$, $\eta>0$.
For $h(n)n^{it}$ the analogous quotient is
$(\sum_d\beta(d)d^{-(s-it)})/\zeta(s-it)$. We claim that for every $\nu>0$,
in the respective families,
\begin{align*}
 \sup_{\chi\ne\chi_0}|S_h(x;\chi)|&\ll_{h,\xi,\nu} x^{1/2+\xi}q^\nu,\\
 \sup_{0\le t\le T}|S_h(x;z_t)|&\ll_{h,\xi,\nu} x^{1/2+\xi}T^\nu .
\end{align*}
We may take $0<\nu<1$. Choose
$0<\eta<\min\{\nu/4,(1/2-\xi)/2\}$ and shift the Perron contour of
height $R^3$ to $\Re s=1/2+\xi+\eta$, using $\lfloor x\rfloor+1/2$
as the cutoff. The argument of Lemma~\ref{lem:strip} bounds the reciprocal
by $O_{\xi,\eta,\nu}(R^{\nu/4})$ for $1/2+\xi+\eta\le\Re s\le2$ and
$|\Im s|\le2R^3$, with $s$ here denoting the argument of $L$ or $\zeta$.
Indeed, about $2+i\Im s$ take the outer radius $3/2-\xi-\eta/4$,
apply Borel--Carath\'eodory at radius $3/2-\xi-\eta/2$, and interpolate
between this radius and $1/2$ at radius $3/2-\xi-\eta$. For $\zeta$ and
$|\Im s|\le4$ use compactness, since $1/\zeta$ is holomorphic also at $1$.
The shifted vertical integral is
$O_{h,\xi,\nu}(x^{1/2+\xi+\eta}R^{\nu/4}\log R)$.
The two horizontal integrals and the truncation error together are
$O_{h,\xi,\nu}(xR^{-3}(R^{\nu/4}+\log(2x)))$. This proves the claim.

In the discrete case, the summatory estimate following
\eqref{eq:principal} shows that the principal character contributes
$o(x)$ to $M_2$ as $q\to\infty$, uniformly for $\sqrt q<x<q$.
Thus for $q$ sufficiently large in terms of $h$, the nonprincipal
characters contribute $\gg x$ to $M_2$. In the continuous case we
already have $Z_2\gg x$ on the full interval of integration.
In each case apply $|S_h|^2\le(\sup |S_h|)^{2-k}|S_h|^k$
on the family covered by the pointwise estimate, with
$\nu<\eps/(2-k)$, to obtain \eqref{eq:finite}.

For the finitely many remaining primes, orthogonality gives
$M_2\gg x$ over all characters. Since $|S_h|\le x$, we have
$M_k\ge x^{k-2}M_2\gg x^{k-1}$. As $x<q$, adjusting the implied
constant in \eqref{eq:finite} covers these primes as well.
Taking $\xi=0$ gives \eqref{eq:GRH}.
\end{proof}

\subsection{Lower bounds for almost all prime moduli}
We test the character sum against sums over squarefree integers.
The fourth moment of a test sum is controlled on average over the
prime modulus by the number of equal products in its support.
We first state the resulting bounds with the powers of $\log\log Q$
made explicit.

Write $\ell=\log Q$ and recall $\gamma_k=(2-k)/2$, $\delta$,
$k_0$ and $\rho(k)$ from Section~\ref{sec:lowerintro}. For fixed $D>0$ put
\[
 K=\ell^{D+2\log 2},\qquad K_*=\ell^{D+1+\delta}(\log\ell)^9,
 \quad W_k=\ell^{-D\gamma_k-\rho(k)}(\log\ell)^{-6+9k/4}
 \quad(4/3\le k<2).
\]

\begin{proposition}\label{prop:half}
Fix an admissible $h\not\equiv1$ and $D>0$. For all sufficiently large
$Q$ in terms of $h$ and $D$, outside a set of $O_D(\Pi(Q)\ell^{-D})$
primes $q\in(Q,2Q]$, uniformly for $\sqrt q<x<q$,
\begin{equation}\label{eq:sieve-lower}
 M_k(h;x,q)\gg_{h,k} x^{k/2}
 \begin{cases}
 K_*^{-(2-k)/2} & (0<k<4/3),\\
 \max\{K^{-(2-k)/2},W_k\} & (4/3\le k<2).
 \end{cases}
\end{equation}
For fixed $0<\eta<1$ and $\sqrt q<x\le(1-\eta)(q-1)$, this holds
for every fixed admissible $h$, with $\eta$ replacing $h$ in the
implied constant and the threshold for $Q$. The exceptional set
may depend on $h$ and $D$ and works for all $x$ and $k$ in these ranges.

For fixed $B>0$ and $c\in\{\mu,\lambda\}$, outside a set of
$O_{B,D}(\Pi(Q)\ell^{-D})$ primes $q\in(Q,2Q]$, we also have
\begin{equation}\label{eq:sieve-beyond}
 M_k(c;x,q)\gg_{k,B}
 \begin{cases}
 x^{k/2}\big(K_*(x/q)^2\big)^{-(2-k)/2} & (0<k<4/3),\\
 q^{k/2}\max\{K^{-(2-k)/2},W_k\} & (4/3\le k<2)
 \end{cases}
\end{equation}
for $q\le x\le q(\log q)^B$. A single exceptional set of this size
suffices for both \eqref{eq:sieve-lower} and \eqref{eq:sieve-beyond}
with $h=c$, simultaneously for both weights and all the indicated
$x$ and $k$.
\end{proposition}

At $k=4/3$ we have $W_{4/3}=K_*^{-1/3}$, and $K_*\le K$ for large
$Q$, so the first line of each bound extends to this endpoint.
For $0<k<4/3$ one has $K_*^{-\gamma_k}=
\ell^{-D\gamma_k-\rho(k)}(\log\ell)^{-9\gamma_k}$.
Absorbing the powers of $\log\ell$ into $\ell^\eps$ gives the
estimate in the introduction.

To explain the change at $k_0$, put
\[
 \kappa=\frac1{\log4},\qquad P(v)=1-v+v\log v,\qquad
 F_k(v)=\gamma_k(D+2v\log2)+\frac k2 P(v)
 \quad(\kappa\le v\le1).
\]
Here $2P(\kappa)=\delta$. For $4/3\le k<2$ the loss in powers of
$\ell$ from a test set with about $v\log\log Y$ prime factors per
integer will be $F_k(v)$. We have
\[
 F'_k(v)=(2-k)\log 2+\frac k2\log v,\qquad
 F''_k(v)=\frac k{2v}>0 .
\]
The minimum occurs at $v_*(k)=\max\{\kappa,2^{-2(2-k)/k}\}$. In
particular $v_*(k)=\kappa$ precisely for $k\le k_0$ in this range.
Substitution gives
\begin{equation}\label{eq:sieve-opt}
 \min_{\kappa\le v\le1} F_k(v)=F_k(v_*(k))=D\gamma_k+\rho(k).
\end{equation}
Indeed, at an interior minimum the terms involving $v_*(k)\log v_*(k)$
and $v_*(k)\log 2$ cancel, leaving $D\gamma_k+k(1-v_*(k))/2$.

For comparison, the two endpoint exponents are
\[
 F_k(\kappa)=\gamma_k(D+1)+k\delta/4,\qquad
 F_k(1)=\gamma_k(D+2\log 2).
\]
They coincide at $4a/(2a+\delta)=1.79952\ldots$, where $a=2\log 2-1$.
For every fixed $k_0<k<2$, strict convexity gives a smaller exponent
than either endpoint. In particular $W_k/K^{-\gamma_k}\to\infty$
for every fixed $4/3\le k<2$, since $v_*(k)<1$. We retain the
positive-density test giving $K^{-\gamma_k}$ as it incurs no loss
in powers of $\log\ell$.

\begin{proof}
Let $Y$ run over the powers of two in $[\sqrt Q/4,Q/4]$. For a set
$\mathcal B\subseteq[1,Y]\cap\N$ of squarefree integers define
\[
 b=|\mathcal B|,\qquad I_{\mathcal B}(\chi)=\sum_{n\in\mathcal B}h(n)\chi(n),
 \qquad
 E(\mathcal B)=\#\{(a,b',c,d)\in\mathcal B^4:ab'=cd\}.
\]
We use a set $\mathcal B_Y$ of positive density and a family
$\mathcal A_Y(v)$ in which we prescribe the number of prime factors.

\smallskip
\noindent\emph{Counting equal products.}
Write $L=\log Y$, $L_2=\log L$. We shall use the elementary estimate
\begin{equation}\label{eq:sieve-mean}
 \sum_{n\le z} f(n)\ll \frac{z}{\log(2z)}
             \exp\left(\sum_{p\le z}\frac{f(p)}p\right)\qquad(z\ge1)
\end{equation}
for completely multiplicative $0\le f\le1$. Indeed, Chebyshev's bound gives
\[
 \sum_{n\le z}f(n)\log n
 \le\sum_{m\le z}f(m)\sum_{p^j\le z/m,\ j\ge1}\log p
 \ll z\sum_{m\le z}\frac{f(m)}m .
\]
Bound the last sum by the Euler product over $p\le z$ and estimate the
terms $n\le\sqrt z$ trivially to obtain \eqref{eq:sieve-mean}.

First take
\[
 m=\lfloor L_2-0.1\sqrt{L_2}\rfloor,\qquad
 \mathcal B_Y=\{n\le Y:\mu^2(n)=1,\ \omega(n)\le m\}.
\]
By the Erd\H{o}s--Kac theorem \cite[Chapter~1]{FordNotes} and the
squarefree counting formula,
$|\mathcal B_Y|/Y\ge\Phi(-0.1)-1+6/\pi^2+o(1)>0.06$ for large $Y$,
where $\Phi$ denotes the standard normal distribution function.
Write an equal-product quadruple as $(gu,zw,gz,uw)$ with $(u,z)=1$.
For this set $\Omega(guzw)\le2m$. By \eqref{eq:sieve-mean},
$F(z)=\sum_{n\le z}2^{-\Omega(n)}\ll z/\sqrt{\log(2z)}$.
Grouping by $2^j\le\max(u,z)<2^{j+1}$ gives
\begin{equation}\label{eq:sieve-dense}
 \begin{aligned}
 E(\mathcal B_Y)&\le 2^{2m}\sum_{j=0}^{J} F(2^{j+1})^2 F(Y/2^j)^2\\
 &\ll Y^2 L^{2\log 2-1}L_2\exp(-0.2(\log 2)\sqrt{L_2}),
 \qquad J=\lfloor L/\log 2\rfloor .
 \end{aligned}
\end{equation}
Here $\sum_{j=0}^J((1+j)(1+J-j))^{-1}\ll\log(2+J)/(1+J)$.

\smallskip
\noindent\emph{Test sets with a prescribed number of prime factors.}
Let $\Omega(n;t)=\sum_{p^j\mid n,\,p\le t,\,j\ge1}1$.
Following de la Bret\`eche, Munsch and Tenenbaum \cite{BMT}, for
$\kappa\le v\le1$ let $\mathcal A_Y(v)$ consist of squarefree
$n\le Y$ satisfying
\[
 \Omega(n)=\lfloor vL_2\rfloor,\qquad
 \Omega(n;t)\le v\log\log(3t)+C\qquad(1\le t\le Y).
\]
Set $\tau(v)=2v\log 2-1$ and
\[
 R_Y(v)=
 \begin{cases}
 L_2 & (v=\kappa),\\
 1/\tau(v) & (\kappa<v\le1).
 \end{cases}
\]
For a sufficiently large absolute $C$ we claim, uniformly in $v$,
\begin{equation}\label{eq:sieve-sparse}
 \begin{aligned}
 |\mathcal A_Y(v)|&\gg Y L^{-P(v)}L_2^{-3/2},\\
 E(\mathcal A_Y(v))&\ll Y^2 L^{-2P(v)+\tau(v)} R_Y(v).
 \end{aligned}
\end{equation}

For the first estimate we use the squarefree construction underlying
\cite[Lemma~2.1]{BMT}. In \cite[Theorem~1 and \S4]{Ford07} take
\[
 m=\lfloor v L_2\rfloor,\qquad \alpha=1/v,\qquad \beta=C/v .
\]
Denote Ford's three auxiliary parameters by $u_{\rm F},v_{\rm F},w_{\rm F}$.
With braces denoting the fractional part, we have
\[
 (u_{\rm F},v_{\rm F},w_{\rm F})=(C,vL_2,C+1+\{vL_2\}).
\]
We may take $A=1$ and $\eps=1/2$ in Ford's theorem. Indeed $m\le L_2$,
$\alpha-\beta\le1$ and $1\le\alpha\le\log4$. Thus the same $C$
ensures $w_{\rm F}\ge3/2$ and
\[
 e^{\alpha(w_{\rm F}-1)}-e^{\alpha(w_{\rm F}-2)}
 \ge e^{C-1}(e-1)\ge3/2
\]
throughout the interval. As noted in \cite[Lemma~2.1]{BMT}, the
lower bound in \cite[\S4]{Ford07} counts squarefree $n\le Y$
with prime factors $p_1<\cdots<p_m$ satisfying
$\log\log p_j\ge(j-C)/v$ for every $j$. If $\Omega(n;t)=j>0$,
then $p_j\le t$, so these integers belong to $\mathcal A_Y(v)$.
Since $(u_{\rm F}+1)w_{\rm F}\asymp1$ uniformly in $v$,
\cite[Theorem~1 and (1.7)]{Ford07} and Stirling's formula give
\[
 |\mathcal A_Y(v)|\gg \frac1m\,\frac{Y}{L}\,
        \frac{L_2^{m-1}}{(m-1)!}
 \asymp Y L^{-P(v)} L_2^{-3/2}.
\]
The last comparison is uniform since $m\asymp L_2$ and
$L_2 P(m/L_2)=L_2 P(v)+O(1)$.

To bound the energy, use the same parametrization $(gu,zw,gz,uw)$.
The support condition gives $\max(g,w)\max(u,z)\le Y$. Dropping
coprimality and interchanging the two pairs if necessary, we need
only count solutions with $\max(u,z)\le\sqrt Y$, at a cost of a
factor of two. For $t/2\le\max(u,z)<t$ with
$t$ a power of two in $[2,2\sqrt Y]$, put $J_t=\log(3t)$ and
$Z=2Y/t$. The conditions on $gu$ and $zw$ imply
\[
 \Omega(guzw)\le2v L_2,\qquad
 \Omega(uz)+\Omega(gw;t)\le2v\log J_t+2C .
\]
Weighting these inequalities by powers of $v$ and $1/2$,
respectively, bounds the count in this group by
\[
 2^{2C} L^{-2v\log v} J_t^{2v\log 2}
 \left(\sum_{u\le t}(v/2)^{\Omega(u)}\right)^2
 \left(\sum_{g\le Z}v^{\Omega(g)}2^{-\Omega(g;t)}\right)^2 .
\]
By \eqref{eq:sieve-mean} and Mertens' estimate, the two sums are
$\ll t J_t^{v/2-1}$ and $\ll Z L^{v-1}J_t^{-v/2}$, respectively,
since $\log Z\asymp L$ and $Z\ge t/2$. Thus the group contributes
\[
 \ll Y^2 L^{-2P(v)} J_t^{\tau(v)-1}.
\]
For $t=2^j$ we have $J_t\asymp j$ and $j\ll L$. The sum of
$j^{\tau(v)-1}$ over this range is $O(L_2)$ at $v=\kappa$ and
$O(L^{\tau(v)}/\tau(v))$ for $v>\kappa$, by integral comparison.
This proves \eqref{eq:sieve-sparse}.

\smallskip
\noindent\emph{A grid independent of the moment order.}
For each $Y$ use only the parameters
\[
 \mathcal V_Y=\{v_j=\kappa+j/\sqrt{L_2}:
 0\le j\le\lfloor(1-\kappa)\sqrt{L_2}\rfloor,\ j\in\Z\}.
\]
The spacing allows us to sum the losses in \eqref{eq:sieve-sparse}.
Indeed $\tau(v_j)=2j\log 2/\sqrt{L_2}$, so
\begin{equation}\label{eq:sieve-grid}
 \sum_{v\in\mathcal V_Y} R_Y(v)
 \ll L_2+\sqrt{L_2}\log(2L_2)\ll L_2.
\end{equation}
The same spacing suffices to approximate the minimum in
\eqref{eq:sieve-opt}. If $v_*(k)=\kappa$, take $v=v_0$. Otherwise take
a nearest grid point, so $|v-v_*(k)|\le L_2^{-1/2}$. Since
$F'_k(v_*(k))=0$ in the latter case and $F''_k(v)\le1/\kappa$,
Taylor's theorem gives in both cases
\begin{equation}\label{eq:sieve-round}
 0\le F_k(v)-F_k(v_*(k))\ll L_2^{-1},
 \qquad \ell^{-F_k(v)}\asymp\ell^{-F_k(v_*(k))} .
\end{equation}
Here $L_2=\log\ell+O(1)$ uniformly over our lengths.

\smallskip
\noindent\emph{A common exceptional set.}
Write $I=I_{\mathcal B}$ and put
\[
 \E_q^*F=\frac1{q-1}\sum_{\substack{\chi\bmod q\\\chi\ne\chi_0}}F(\chi),
 \qquad \E_q^*1=\frac{q-2}{q-1}.
\]
The coefficients in $I(\chi)^2=\sum_{n\le Y^2}a_n\chi(n)$ are independent
of $q$ and satisfy $\sum_n|a_n|^2\le E(\mathcal B)$.
By the Gauss sum expansion for nonprincipal characters modulo a prime
and orthogonality,
\[
 (q-1)\E_q^*|I|^4
 \le\sum_{a=1}^{q-1}\left|\sum_{n\le Y^2}a_n e(an/q)\right|^2 .
\]
Set $R=2Q$ and pad the coefficients with zeros to length
$N=\max(Y^2,\lceil 4Q\rceil)$. Write $N=R^{1+\nu}$, so $0<\nu<1$ and
\[
 (1-\nu)\log R=\log(R^2/N)\asymp\log(R/Y).
\]
Wolke's large sieve for prime moduli \cite[eq.~(5)]{Baier} gives
\[
 \sum_{\substack{q\le R\\q\ {\rm prime}}}\ \sum_{a=1}^{q-1}
 \left|\sum_{n\le N}a_n e(an/q)\right|^2
 \ll \frac{R^2\log\log R}{\log(R^2/N)}\sum_{n\le N}|a_n|^2 .
\]

We check that the implied constant stays bounded as $\nu$ approaches
$1$. If $N>R^2/(\log R)^4$, the classical large sieve suffices,
since $N+R^2\le2R^2$ and $\log(R^2/N)<4\log\log R$.
Otherwise apply \cite[Theorem~2, (14) and \S3]{Baier} with the primes
up to $R$. In Baier's notation $M=0$, $U=1$, $C\ll(1-\nu)^{-1}$
and $X\ll\log\log R$. Here $S_t$ counts positive integers $m$
for which $tm$ is prime and $tm\le R$. For $t>1$ this requires
$m=1$ and $t$ prime. Hence, since $\sqrt N<R$,
\[
 \max_{j\le\sqrt N}\sum_{t\mid j}S_t
 =\pi(R)+\max_{j\le\sqrt N}\omega(j)\ll R/\log R,
 \qquad \sqrt N\log\log(10N)\ll R/\log R .
\]
The factor multiplying $\sum_{n\le N}|a_n|^2$ in (14) of \cite{Baier}
is therefore
\[
 \ll\frac{N+R^2\log\log R/\log R}{1-\nu}
 \ll\frac{R^2\log\log R}{\log(R^2/N)} .
\]
Restricting to $Q<q\le2Q$ and using $\sum_n|a_n|^2\le E(\mathcal B)$,
we conclude that
\begin{equation}\label{eq:sieve-primes}
 \sum_{\substack{Q<q\le2Q\\q\ {\rm prime}}}(q-1)\E_q^*|I|^4
 \ll \frac{Q^2\log\log Q}{\log(2Q/Y)}E(\mathcal B).
\end{equation}
Outside a set of $O_D(\Pi(Q)\ell^{-D})$ primes we therefore have,
simultaneously for every $Y$ and $v\in\mathcal V_Y$,
\begin{equation}\label{eq:sieve-tests}
 \begin{aligned}
 \E_q^*|I_{\mathcal B_Y}|^4&\le Y^2K,\\
 \E_q^*|I_{\mathcal A_Y(v)}|^4
   &\le Y^2\ell^{D+2v\log2-2P(v)}(\log\ell)^3 .
 \end{aligned}
\end{equation}
Indeed $\Pi(Q)\asymp Q/\ell$, $L\asymp\ell$ and
$\sum_Y1/\log(2Q/Y)\ll\log\ell$ by the dyadic spacing of $Y$.
For the first inequality, \eqref{eq:sieve-dense} and
\eqref{eq:sieve-primes} bound the proportion failing for some $Y$ by
\[
 \ll K^{-1}\ell^{2\log 2}(\log\ell)^3 e^{-c_1\sqrt{\log\ell}}
 \ll \ell^{-D}
\]
for an absolute $c_1>0$. For the second, the proportion failing
at a given pair $(Y,v)$ is, by \eqref{eq:sieve-primes} and
\eqref{eq:sieve-sparse}, at most a constant times
\[
 \frac{\ell\log\ell}{\log(2Q/Y)}
 \frac{\ell^{-2P(v)+\tau(v)}R_Y(v)}
      {\ell^{D+2v\log2-2P(v)}(\log\ell)^3}
 =\frac{\ell^{-D} R_Y(v)}{(\log\ell)^2\log(2Q/Y)} .
\]
Summing first over $v$ by \eqref{eq:sieve-grid} and then over $Y$
gives $O(\ell^{-D})$ as claimed.

\smallskip
\noindent\emph{Mixed moments below the modulus.}
For $\sqrt q<x<q$ choose the largest available $Y\le x$. Then
$Y\asymp x$ since $x<2Q$. For each of our tests, write
$S=S_h(x;\chi)$. Since $|h(n)|=1$ on the test set,
orthogonality gives
\begin{equation}\label{eq:sieve-mix}
 \left|\E_q^* S\overline I\right|
 \ge b\left(1-\frac{|\sum_{n\le x}h(n)|}{q-1}\right).
\end{equation}
If $h\not\equiv1$, choose a fixed $m\ge2$ with $h(m)\ne1$.
For $n\le x/m$ coprime to $m$, the pairs $\{n,mn\}$ are disjoint
and $|h(n)+h(mn)|\le|1+h(m)|<2$. There are $\gg_m x$ such pairs.
Hence $|\sum_{n\le x}h(n)|\le(1-c_h)\lfloor x\rfloor$ for some
$c_h>0$ and all sufficiently large $x$ in terms of $h$. Thus the left side of
\eqref{eq:sieve-mix} is $\gg_h b$. If $x\le(1-\eta)(q-1)$, the
parenthesis is at least $\eta$ for every admissible $h$.

\smallskip
\noindent\emph{Mixed moments beyond the modulus.}
Take $h=c\in\{\mu,\lambda\}$ and the largest available $Y\asymp Q$.
We claim that $|\E_q^*S\overline I|\gg b$ holds simultaneously for
$\mathcal B_Y$ and all $\mathcal A_Y(v)$ with $v\in\mathcal V_Y$
throughout $q\le x\le q(\log q)^B$, after excluding another
$O_{B,D}(\Pi(Q)\ell^{-D})$ primes. Fix one such test set $\mathcal B$.
Let $N$ be the least power of two at least $2Q(\log(2Q))^B$ and put
\[
 D'_{q}(x)=\sum_{\substack{m\le x,\ n\in\mathcal B\\
                       m\equiv n\bmod q,\ m\ne n}} c(m)\overline{c(n)} .
\]
No terms with $q\mid m$ occur since $n<q$. The proof of
\eqref{eq:maximal-coeff} with only the $m$-sum truncated gives
\[
 \sum_{d\in\Z}\sup_{x\le N}
 \left|\sum_{\substack{m\le x,\ n\in\mathcal B\\m-n=d}}
              c(m)\overline{c(n)}\right|^2
 \ll \log^2(2N)\|F_N\|_\infty^2 b .
\]
Indeed, the single cutoff kernel costs $O(\log(2N))$ in the
$\ell^2$ norm, and by Parseval the squared norm of the test
polynomial on the circle is $b$. Since $N<Q^2$, each nonzero
difference $d=jq$ with $|d|\le N$ determines $q>Q$ uniquely.
Cauchy--Schwarz in $j$ therefore gives
\[
 \sum_{\substack{Q<q\le2Q\\q\ {\rm prime}}}\sup_{x\le N}|D'_q(x)|^2
 \ll (N/Q)\log^2(2N)\|F_N\|_\infty^2 b .
\]
For all the tests we have $b\gg Q/\ell$ by the counting estimates
above, since $P(v)\le P(\kappa)<1$ and $Y\asymp Q$. Also
$\|F_N\|_\infty\ll_A N\ell^{-A}$ for every fixed $A>0$
by \eqref{eq:exp}. For each test the number of primes for which
the supremum exceeds $b/\ell$ is therefore
$\ll_{A,B}Q\ell^{3B+5-2A}$. Summing over the
$O(\sqrt{\log\ell})$ tests gives $O_{B,D}(\Pi(Q)\ell^{-D})$
on taking $2A\ge3B+D+7$.
The principal term in the mixed moment has modulus at most
\[
 \frac{b}{q-1}\left(\|F_{\lfloor x\rfloor}\|_\infty+x/q\right)=o(b)
\]
uniformly in this range. The diagonal is $b$, proving the claim.
Also $M_2(c;x,q)\le2x$ off an exceptional set of the same size
by the estimate $M_2/x\le 1+V_q$ and \eqref{eq:maximal-average},
with the parameters in the proof of Theorem~\ref{thm:main}. We take
the union of these exceptional sets and those in \eqref{eq:sieve-tests}
for both weights and all the tests. This union is independent of
$x$ and $k$.

\smallskip
\noindent\emph{Passage to lower moments.}
For every test and in both ranges we have $M_2\le2x$ and
$|\E_q^*S\overline I|\ge c_0 b$, where $c_0>0$ depends only on $h$
or $\eta$ below the modulus and is absolute beyond it. Orthogonality
gives $\E_q^*|I|^2\le b$. For $4/3\le k<2$ put $p=k/(k-1)\in(2,4]$.
With norms taken under $\E_q^*$, H\"older's inequality and interpolation
give
\[
 c_0 b\le M_k^{1/k}\|I\|_{p,*}
 \le M_k^{1/k} b^{(4/p-1)/2}(\E_q^*|I|^4)^{(2-4/p)/4}.
\]
Here we used the full moment to bound $\E_q^*|S|^k$. Consequently
\[
 M_k\ge c_0^k b^{2-k/2}(\E_q^*|I|^4)^{-(2-k)/2}.
\]
For $\mathcal B_Y$, the bound $b\gg Y$ and \eqref{eq:sieve-tests}
give $M_k\gg_{c_0,k}Y^{k/2}K^{-\gamma_k}$.
For $\mathcal A_Y(v)$ we obtain, for every $v\in\mathcal V_Y$,
\[
 \begin{aligned}
 M_k&\gg_{c_0,k}
 \big(Y\ell^{-P(v)}(\log\ell)^{-3/2}\big)^{2-k/2}
 \big(Y^2\ell^{D+2v\log2-2P(v)}(\log\ell)^3\big)^{-\gamma_k}\\
 &=Y^{k/2}\ell^{-F_k(v)}(\log\ell)^{-6+9k/4}.
 \end{aligned}
\]
Here the coefficient of $P(v)$ in the loss is
$2-k/2-2\gamma_k=k/2$. We can now choose $v$ as in
\eqref{eq:sieve-round}. Together with \eqref{eq:sieve-opt} this
gives $M_k\gg_{c_0,k}Y^{k/2}W_k$ without enlarging the exceptional set.
In particular, $M_{4/3}\gg_{c_0}Y^{2/3}K_*^{-1/3}$.
For $0<k<4/3$ put $\theta=(2-4/3)/(2-k)$. Using
$M_{4/3}\le M_k^\theta M_2^{1-\theta}$ gives
\[
 M_k\gg_{c_0,k} x^{k/2}\big(K_*(x/Y)^2\big)^{-(2-k)/2}.
\]
Taking $Y\asymp x$ below the modulus and $Y\asymp q$ beyond it
proves \eqref{eq:sieve-lower} and \eqref{eq:sieve-beyond}.
\end{proof}

\subsection{Interpolation and examples}
Harper \cite[Theorems~2 and~3]{Harper26} proves lower bounds of order
\eqref{eq:scale} for admissible character weights up to $q^{0.499}$ and
for unweighted zeta sums up to $T^{0.499}$. Any fixed exponent below $1/2$
is allowed. The same paper describes an extension to $x\le0.99q$ for
unweighted character sums in companion work.

The distinction between weighted and unweighted sums matters in the
long range. The extension beyond $\sqrt q$ in de la Bret\`eche,
Munsch and Tenenbaum \cite[\S6, (6.2)]{BMT} uses P\'olya's formula
for the unweighted sum. For weights of modulus one the short-sum
argument applies up to $\sqrt q$ (see also \cite[p.~3]{Harper26}).
In Proposition~\ref{prop:half} we vary the prime-factor count in the
squarefree construction of \cite[Lemma~2.1]{BMT} and \cite[\S4]{Ford07}.
Averaging over the prime modulus controls the fourth moments for all
$v\in\mathcal V_Y$ at once, by \eqref{eq:sieve-grid} and
\eqref{eq:sieve-primes}.

For either family let $S=S_h(x;z)$ and put $B=\sqrt{x}/(\log\log x)^{1/4}$.
Here $\E$ and the unstarred norms refer to the full probability average.
To prove $A_k\gg_k B^k$ for all fixed $0<k<2$, it suffices to show
\begin{equation}\label{eq:interp}
 A_{4/3}\gg B^{4/3},\qquad A_{3/2}\ll B^{3/2}.
\end{equation}
For $k\ge4/3$ this follows from monotonicity of the norms. For $k<4/3$
use $A_{4/3}\le A_k^\theta A_{3/2}^{1-\theta}$ with
$\theta=(3/2-4/3)/(3/2-k)$. By duality,
\[
 \sup_{\|I\|_4\le B}|\E S\overline I|=B\|S\|_{4/3}.
\]
Thus the first estimate in \eqref{eq:interp} is equivalent, up to constants,
to the existence of a test function with $\|I\|_4\ll B$ and
$|\E S\overline I|\gg B^2$. The difficulty in applying the method of
\cite[\S1.1]{Harper26} at half length is to prove these two estimates
independently. For $h=\mu,\lambda$, neither the power loss in
\eqref{eq:GRH} nor the logarithmic loss in Proposition~\ref{prop:half}
gives the desired lower bound there.

For $h=1$ and $x=(q-1)/2$ we have $\E_q^*|S|^2=x-x^2/(q-1)=x/2$.
The Montgomery--Vaughan bound recalled in \cite[\S1]{Harper26} gives
$\E_q^*|S|^4\ll q^2$, so interpolation yields
$M_k(1;x,q)\asymp_k x^{k/2}$. For $x=T/2$ the localized second moment
above is $\gg T$, while \cite[\S1, pp.~3--4]{Harper23} gives
$T^{-1}\int_{T/2}^T|S_1(x;z_t)|^4\,dt\ll T^2$.
Thus $Z_k(1;T/2,T)\asymp_k T^{k/2}$.

At $x=q-1$ all the nonprincipal unweighted sums vanish. Hence
$M_k(1;q-1,q)=(q-1)^{k-1}$, which is $o(x^{k/2}(\log x)^{-C})$
for every fixed $C>0$. This explains why \eqref{eq:sieve-lower}
requires $h\not\equiv1$ when the length can approach $q-1$.
It also explains the restriction on $h$ in \eqref{eq:finite}.
On any infinite sequence of primes satisfying its zero-free hypothesis,
the first bound would fail for $h=1$ whenever
$0<\eps<(2-k)(1/2-\xi)$, since then $k/2-\xi(2-k)-\eps>k-1$.

At this same length $D_{q,1}(2,1;q-1)=(q-1)/2$, since exactly half of the solutions of
$2m\equiv n\bmod q$ with $1\le m,n\le q-1$ satisfy $2m=n$.
Thus the upper bound at the scale \eqref{eq:scale} may hold even when
the hypothesis of Theorem~\ref{thm:criterion} fails. Together the two
lengths rule out a uniform two-sided estimate at that scale for all
admissible weights.

Finally, suppose that $h$ is sampled as a Steinhaus random multiplicative
function. For each fixed $\chi$ and $x<q$ the vector
$(h(n)\chi(n))_{n\le x}$ has the Steinhaus law, as does $(h(n)n^{it})_{n\le x}$
for every fixed $t$. Fubini's theorem and \cite[Theorem~1]{Harper20}
give, as in \cite[p.~9]{Harper23},
\[
 \E_h M_k(h;x,q)=\E_h Z_k(h;x,T)
 =\E_f\left|\sum_{n\le x}f(n)\right|^k
 \asymp_k \frac{x^{k/2}}{(\log\log x)^{k/4}} .
\]
In particular, a lower bound $\gg_k x^{k/2}$ at half length with
a constant uniform over all weights of modulus one would contradict
this average. For $\mu$ and $\lambda$, matching lower bounds at the
scale \eqref{eq:scale} near the modulus or height remain open.

\section{From the length of the sums to the zeros of zeta}\label{sec:zeros}

\subsection{Recovering the ordinary summatory function}
Write $C(u)=\sum_{n\le u}c(n)$, with $C(u)=0$ for $0<u<1$. Given
$X\ge1$, choose an integer $y\le X$ maximizing $|C(y)|/\sqrt y$.
Since $C$ is constant between successive integers, we have
\begin{equation}\label{eq:peak}
 |C(u)|\le |C(y)|\sqrt{u/y}\qquad(0<u\le X).
\end{equation}
This choice is made before choosing a modulus or height. We will use
the moment estimate only at $y$.

\medskip
\noindent\emph{Characters.}
Put $C_q(u)=\sum_{n\le u,\,q\nmid n}c(n)$. For $\mu$, separating the
multiples of $q$ gives $C(u)=C_q(u)-C_q(u/q)$, while for $\lambda$
complete multiplicativity gives $C(u)=C_q(u)-C(u/q)$. Consequently
\[
 C_q(y)=
 \begin{cases}
 \sum_{j\ge0}C(y/q^j),&c=\mu,\\
 C(y)+C(y/q),&c=\lambda .
 \end{cases}
\]
By \eqref{eq:peak},
$|C_q(y)-C(y)|\le |C(y)|/(\sqrt q-1)$. For all sufficiently large
primes $q$, retaining the principal character therefore gives
\begin{equation}\label{eq:recoverq}
 |C(y)|^k\le 2^k |C_q(y)|^k\le 2^k(q-1)M_k(c;y,q).
\end{equation}

\medskip
\noindent\emph{Zeta sums.}
By \eqref{eq:peak}, $\int_1^y |C(u)|\,du/u\le2|C(y)|$.
Partial summation for $0\le t\le1/4$ yields
\[
 |S_c(y;z_t)|=\left|y^{it}C(y)-it\int_1^y C(u)u^{it-1}\,du\right|
 \ge\tfrac12|C(y)|.
\]
Integrating over this fixed interval gives, for $T\ge1/4$,
\begin{equation}\label{eq:recoverT}
 |C(y)|^k\le 2^{k+2}T Z_k(c;y,T).
\end{equation}

\newpage
\subsection{Power ranges and boundary residues}
\begin{proof}[Proof of Theorem~\ref{thm:zeros}]
If $y$ is sufficiently large, take $q=q_y$ in \eqref{eq:recoverq}
when \eqref{eq:longq} holds, or $T=y^{1/A}$ in \eqref{eq:recoverT}
when \eqref{eq:longT} holds. In either case,
\[
 \frac{|C(X)|}{\sqrt X}\le\frac{|C(y)|}{\sqrt y}
 \ll y^{1/(Ak)}\le X^{1/(Ak)}.
\]
Bounded choices of $y$ contribute only $O(\sqrt X)$ to $C(X)$.
Thus $C(X)\ll X^\alpha$. If the selected normalized moment tends
to zero, the middle bound is $o(y^{1/(Ak)})$ as $y\to\infty$.
Separating bounded and large $y$ proves $C(X)=o(X^\alpha)$.
More quantitatively, a bound $\ll y^{k/2}/(\log\log y)^{k/4}$ at
the selected parameter gives
\begin{equation}\label{eq:quantitativeC}
 |C(X)|\ll X^\alpha/(\log\log X)^{1/4},
\end{equation}
since $y^{1/(Ak)}/(\log\log y)^{1/4}$ is eventually increasing.

For $\Re s>1$, the Euler products and partial summation give
\begin{equation}\label{eq:quotients}
 \frac{F_c(s)}{s}=\frac{G_c(s)}{s\zeta(s)}
     =\int_1^\infty C(x)\frac{dx}{x^{1+s}} .
\end{equation}
The integral is holomorphic for $\Re s>\alpha$. Uniqueness of
meromorphic continuation and the nonvanishing of $G_c$ in
$\Re s>1/2$ prove \eqref{eq:open}. If $\Re\rho=\alpha$ and
$v>0$, the integral at $\rho+v$ is $O(1/v)$. A zero of $\zeta$
at $\rho$ must therefore be simple.

To control the residues simultaneously, put
\[
 f(u)=e^{-\alpha u}C(e^u),\qquad
 d\nu_v(u)=ve^{-vu}\,du\quad(u\ge0),\qquad
 U=\limsup_{u\to\infty}|f(u)|.
\]
These are probability measures and
$\limsup_{v\downarrow0}\|f\|_{L^2(\nu_v)}^2\le U^2$,
since $f$ is bounded and every bounded interval has vanishing
$\nu_v$-mass. Choose any finite collection of distinct boundary
zeros $\rho_j=\alpha+i\gamma_j$. With the inner product linear
in its first argument, \eqref{eq:quotients} gives
\[
 \langle f,e^{i\gamma_j u}\rangle_{\nu_v}
 =\frac{vG_c(\rho_j+v)}{(\rho_j+v)\zeta(\rho_j+v)}
 \longrightarrow \frac{G_c(\rho_j)}{\rho_j\zeta'(\rho_j)} .
\]
The Gram matrix of the exponentials has entries
$v/(v-i(\gamma_j-\gamma_{j'}))$ and tends to the identity as
$v\downarrow0$. Hence the squared norm of the orthogonal projection
of $f$ onto their span tends to the sum of the squared moduli of
these residues. Each projection has norm at most $\|f\|_{L^2(\nu_v)}$.
Taking the supremum over finite collections gives \eqref{eq:residues}.
When $U=0$, no boundary zero is possible, which proves \eqref{eq:boundary}.
For arbitrarily large fixed $A$ at a fixed $k$, \eqref{eq:open}
excludes every zero to the right of the critical line. The functional
equation then gives the Riemann hypothesis.
\end{proof}

For the limiting column of Table~\ref{tab:powers}, fix $A$ and a point
$s$ with $\Re s>1/2+1/(2A)$. Take an available $k<2$ sufficiently close
to $2$ that $1/(Ak)<\Re s-1/2$. Then \eqref{eq:open} excludes a zero at
$s$. Taking $1/(Ak)<1/(2A)+\eps$ proves the summatory estimate in
\eqref{eq:limit}. No uniformity of the constants as $k\uparrow2$ is
needed, and this argument does not reach the limiting boundary.

\subsection{Other upper limits on the length}
Fix $c\in\{\mu,\lambda\}$ and a real $k>0$.
Let $L$ be one of the two eventually increasing functions below and
let $U(y)$ solve $L(U(y))=y$ for large $y$. Suppose that for each
sufficiently large integer $y$ a moment bound $\ll y^{k/2}$ holds
either at $T=U(y)$ or at some prime $U(y)\le q\le2U(y)$. This follows,
in particular, from a uniform bound for $R<x\le L(R)$ in either
family, by Bertrand's postulate in the character case. At the
maximizing length in \eqref{eq:peak}, \eqref{eq:recoverq} or
\eqref{eq:recoverT} gives $|C(y)|/\sqrt y\ll U(y)^{1/k}$.
Since $U$ is eventually increasing, it follows that
$|C(X)|\ll\sqrt X\,U(X)^{1/k}$.

\medskip
\noindent\emph{Logarithmic factors.}
Let $L(R)=R^A(\log R)^B$, with $A>1$ and $B\in\R$.
Then $U(X)\asymp_{A,B} X^{1/A}(\log X)^{-B/A}$, whence
\begin{equation}\label{eq:logsC}
 |C(X)|\ll_{A,B,k} X^{1/2+1/(Ak)}(\log X)^{-B/(Ak)} .
\end{equation}
For every fixed $B$ this excludes zeros in $\Re s>1/2+1/(Ak)$ by
\eqref{eq:quotients}. For $B>0$ the boundary is also zero-free by the
little-$o$ argument above. If $B\le0$ and $\Re s_0=1/2+1/(Ak)$,
the tail of the integral in \eqref{eq:quotients} at $s=s_0+v$,
$0<v<1$, is bounded in modulus by a constant times
\[
 \int_2^\infty u^{-1-v}(\log u)^{-B/(Ak)}\,du
 \le v^{-1+B/(Ak)}\int_0^\infty e^{-w}w^{-B/(Ak)}\,dw .
\]
A zero of multiplicity $m$ gives a pole of order $m$. Thus
$m\le\lfloor1-B/(Ak)\rfloor$. In particular, when $B=0$ the big-$O$
bound allows at most simple zeros on the boundary.

\medskip
\noindent\emph{Lengths exceeding every fixed power.}
For $L(R)=\exp((\log R)^\kappa)$ with $\kappa>1$ we have
$U(X)=\exp((\log X)^{1/\kappa})$. The same inequalities yield
\begin{equation}\label{eq:superpowerC}
 |C(X)|\ll_{\kappa,k}\sqrt X\exp\left(\frac{(\log X)^{1/\kappa}}k\right)
 \ll_{\kappa,k,\eps} X^{1/2+\eps}\qquad(\eps>0).
\end{equation}
Equation~\eqref{eq:quotients} again gives the Riemann hypothesis.

The recovery argument also applies to a fixed admissible weight $g$
if the same moment hypothesis holds with $g$ in place of $c$.
In the character case let $C,C_q$ denote the corresponding summatory
functions and take the same maximizing $y$. Unique factorization gives
$C(u)=\sum_{j\ge0}g(q^j)C_q(u/q^j)$. Hence, for
$B_q=\sup_{1\le u\le y}|C_q(u)|/\sqrt u$,
\[
 \sup_{1\le u\le y}
 \frac{|C(u)-C_q(u)|}{\sqrt u}\le\frac{B_q}{\sqrt q-1},
 \qquad
 B_q\le\frac{|C(y)|}{\sqrt y}+\frac{B_q}{\sqrt q-1}.
\]
These estimates imply $|C_q(y)|\ge |C(y)|/2$ for all sufficiently
large $q$. The continuous argument is unchanged. We therefore obtain
holomorphic continuation of the Dirichlet series of $g$ to the
corresponding open half-plane. For $g\in\C$, \eqref{eq:beta} writes
this series as $(\sum_d\beta(d)d^{-s})/\zeta(s)$. A zero of the
numerator could cancel a zero of $\zeta$. For $\mu$ and $\lambda$
the explicit numerators preclude such cancellation in $\Re s>1/2$.


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\bibitem{Baier}
S. Baier, \emph{The large sieve with sparse sets of moduli},
\arxivref{math/0508417}. We use the estimate of Wolke in (5).

\bibitem{Banks}
W. D. Banks, \emph{On the OpenAI proof that Landau--Siegel zeros do not exist},
preprint (2026), \arxivref{2610.15483v1}.

\bibitem{BMT}
R. de la Bret\`eche, M. Munsch and G. Tenenbaum,
\emph{Small G\'al sums and applications}, J. Lond. Math. Soc. (2)
\textbf{103} (2021), no.~1, 336--352. \doiref{10.1112/jlms.12378}.
Numbering follows \arxivref{1906.12203v4}.

\bibitem{CGL}
B. Chen, V. Gupta and Y.~C. Li, \emph{Large value estimates for
Dirichlet polynomials with characters and zero density of Dirichlet
$L$-functions}, 2026 revision, \arxivref{2507.08296v2}.

\bibitem{Davenport}
H. Davenport, \emph{On some infinite series involving arithmetical functions. II},
Quart. J. Math. Oxford Ser. \textbf{8} (1937), 313--320.
\doiref{10.1093/qmath/os-8.1.313}.

\bibitem{Ford07}
K. Ford, \emph{Generalized Smirnov statistics and the distribution
of prime factors}, Funct. Approx. Comment. Math. \textbf{37} (2007),
no.~1, 119--129. \doiref{10.7169/facm/1229618745}.
Numbering follows \arxivref{0704.1789v2}.

\bibitem{FordNotes}
K. Ford, \emph{Anatomy of Integers and Random Permutations},
\href{https://ford126.web.illinois.edu/Anatomy_lectnotes.pdf}{course lecture notes},
University of Illinois at Urbana--Champaign.

\bibitem{Harper20}
A. J. Harper, \emph{Moments of random multiplicative functions, I: Low moments,
better than squareroot cancellation, and critical multiplicative chaos},
Forum Math. Pi \textbf{8} (2020), e1, 95 pp.
\doiref{10.1017/fmp.2019.7}.

\bibitem{Harper23}
A. J. Harper, \emph{The typical size of character and zeta sums is $o(\sqrt{x})$},
preprint (2023), \arxivref{2301.04390}.

\bibitem{HarperICM}
A. J. Harper, \emph{Better than squareroot cancellation in number theory},
Proceedings of the International Congress of Mathematicians 2026, Vol.~3.
Page references follow \arxivref{2512.23681}.

\bibitem{Harper26}
A. J. Harper, \emph{Lower bounds for low moments of character sums, I:
Short sums with general multiplicative weights}, preprint (2026),
\arxivref{2607.01184}.

\bibitem{Liu}
B. Liu, \emph{Improved zero-free half-planes for the quasi-Riemann hypothesis},
preprint (2026), \arxivref{2610.12234v2}.

\bibitem{MV}
H. L. Montgomery and R. C. Vaughan,
\emph{Multiplicative Number Theory I. Classical Theory},
Cambridge Studies in Advanced Mathematics \textbf{97},
Cambridge University Press, 2007.

\bibitem{Affine}
OpenAI, \emph{Ordinary two-point correlations of multiplicative functions},
\href{https://mathcommunity.github.io/oai-math-revised/papers/Ordinary-two-point-correlations-of-multiplicative-functions-September-24-2026/final.pdf}{preprint of 24 September 2026},
Corollary~1.3 and Lemma~18.5.

\bibitem{Pintz}
J. Pintz, \emph{Some new density theorems for Dirichlet $L$-functions},
\arxivref{1804.05552v1}.

\bibitem{Richert}
H. E. Richert, \emph{Lectures on Sieve Methods}, notes by S. Srinivasan,
Tata Institute of Fundamental Research, Bombay, 1976,
\href{https://www.math.utoledo.edu/~codenth/Spring_13/3200/NT-books/Lectures_on_Sieve_Methods-Richert.pdf\#page=89}{p.~73, (6.10) and (6.12)}.

\bibitem{TT}
T. Tao and J. Ter\"av\"ainen,
\emph{Quantitative bounds for Gowers uniformity of the M\"obius and von Mangoldt functions},
J. Eur. Math. Soc. \textbf{27} (2025), no.~4, 1321--1384.
\doiref{10.4171/JEMS/1404}. Numbering follows \arxivref{2107.02158v4}.

\bibitem{WX}
V. Y. Wang and M. W. Xu, \emph{Harper's beyond square-root conjecture},
Int. Math. Res. Not. IMRN \textbf{2025} (2025), no.~18, rnaf279.
\doiref{10.1093/imrn/rnaf279}. Numbering follows \arxivref{2405.04094v2}.
\end{thebibliography}
\end{document}